\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{006787a40748924c9bd6dcad01d32bceddc7bd61c58cde4fefec678422923347}
\newcommand{\revB}{03372249ae844d9bf617977ad0792969592bcc11118a3283009dcbf8f7a182c6}
\newcommand{\revC}{3655281faf128078c7f5072c71ef093af23f295367f450245425f604a1d58277}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\rep}[1]{\overline{#1}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\ord}{ord}
\newcommand{\rk}{\rho}
\newcommand{\dfct}{\Delta}
\newcommand{\Mn}[1]{M_{#1}(\mathbb C)}
\newcommand{\MatZ}[2]{\Mat_{#1\times #2}(\mathbb Z)}
\newcommand{\sub}[3]{#1[#2,#3]}
\newcommand{\rQ}[1]{r_{#1}}
\newcommand{\Nq}[2]{N_{#1}(#2)}
\newcommand{\Lq}[2]{L_{#1}(#2)}
\newcommand{\dvs}[2]{d_{#1}(#2)}
\newcommand{\dv}[1]{d(#1)}
\newcommand{\hgt}[1]{h(#1)}
\newcommand{\vp}[2]{v_{#1}(#2)}
\newcommand{\Bc}[3]{B_{#1}^{(#2)}(#3)}
\newcommand{\lS}[2]{\ell_{#1}(#2)}
\newcommand{\ab}[1]{#1^{\mathrm{ab}}}

\title{Rank and logarithmic image bounds for near-additive maps on finite groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rank and logarithmic image bounds on finite groups}

\hypersetup{
  pdftitle={Rank and logarithmic image bounds for near-additive maps on finite groups},
  pdfauthor={Yifeng Li},
  pdfsubject={For a map F from a finite group G to linear maps or matrices with defect D(x,y) = F(xy) - F(x) - F(y): over every field in which |G| is nonzero the mean rank of F is at most 218 times the mean rank of D; over a finite commutative ring in which |G| is a unit the same holds for the logarithm of the image size with 152, and with 25 and a pointwise form for abelian G, while a single map to 1 x 1 matrices defeats every constant when the order of the abelianisation of G is not a unit; for integer matrices the positive parts of these inequalities modulo prime powers are bounded by the p-adic valuations of the determinantal divisors of the defects, their sum by the mean logarithm of these divisors, which is at most nine times the mean height of the values; multiples of the identity on cyclic groups show that no multiple of the mean rational rank of the defects bounds the summed loss},
  pdfkeywords={near-additive maps, rank, approximate homomorphisms, finite groups, finite commutative rings, integer matrices, determinantal divisors, modular images, height, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $F$ be a map from a finite group $G$ to the linear maps between two finite-dimensional vector
spaces, or to the matrices over a ring, and put $D(x,y)=F(xy)-F(x)-F(y)$. Over every field in which
$\card G\ne0$ the mean rank of the values of $F$ is at most $218$ times the mean rank of $D$; the
group need not be commutative. For matrices over a finite commutative ring in which $\card G$ is a
unit, the same inequality for the logarithm of the image size holds with the coefficient $152$, and
with $25$ and a pointwise form if $G$ is abelian, while a single map to $1\times1$ matrices defeats
every constant when the order of the abelianisation of $G$ is not a unit. For integer matrices the
positive parts of the corresponding inequalities modulo prime powers are bounded by the $p$-adic
valuations of the greatest common divisors of the minors of the defects of size their rational rank;
summed over the primes they are at most the mean logarithm of these divisors, which is at most nine
times the mean height of the values. Multiples of the identity on cyclic groups show that no multiple
of the mean rational rank of the defects bounds the summed loss. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Near-additive maps and rank}\label{sec:intro-context}

Let $k$ be a field and $F$ a map from a group $G$ to the $k$-linear maps between two vector spaces.
The defect $\dfct F(x,y)=F(xy)-F(x)-F(y)$ measures how far $F$ is from being additive. The rank
distance between two linear maps is the rank of their difference; for infinite-dimensional spaces it
may be an infinite cardinal. Kazhdan and Ziegler define, for an abelian group
$G$, $r\in\N$ and an infinite-dimensional $k$-vector space $L$, the number $R(G,r,k)\in[0,\infty]$
as the least $R$ such that every map $A\colon G\to\operatorname{End}_k(L)$ whose defects have rank
at most $r$ is within rank $R$ of a homomorphism $\chi\colon G\to\operatorname{End}_k(L)$ at every
$g\in G$, and they write that they do not know whether $R(\Z,2,\C)$ is finite
\cite[\S1, p.~1]{KazhdanZiegler2018}; for a finite cyclic group, any field $k$ and degree two they
state that $C(1,k)\le2$ in their notation \cite[Remark~1.6, p.~2]{KazhdanZiegler2018}. Draisma,
Eggermont, Seynnaeve, Tairi and Ventura formulate the
instance for complex matrices: whether for every $c\in\N$ there is $C(c)$ such that every
$f\colon\Z\to\Mn n$ whose defects have rank at most $c$ admits a matrix $g$ with
$\rank(f(x)-xg)\le C(c)$ for all $x\in\Z$ \cite[Question~1.1, p.~844]{DESTV2024}.

This paper studies the mean form of this problem on finite groups and its arithmetic consequences.
On a finite group we bound the mean rank of the values by the mean rank of the defects over every
field in which the order of the group is nonzero, without a bound for the defects at every pair.
Over a finite commutative ring $S$ we replace the rank by the logarithm of the size of the image:
its mean for the values is bounded by that for the defects when the order of the group is a unit in
$S$, with a pointwise form for abelian groups, and for uniformly small defects the bound holds at
every element with a unit exponent (\cref{thm:groups}); no constant suffices when the order of the
abelianisation is not a unit (\cref{thm:obstruction}). For a map into integer matrices these
results apply modulo every $q$ prime to the order of the group. At an arbitrary prime power the mean
of the logarithms of the image sizes for the values is bounded by that for the defects up to a
correction given by the $p$-adic valuations of the determinantal divisors of the defects. The
determinantal divisor of each defect pays for its corrections at all primes, and the bound summed
over the primes is the mean of the logarithms of these divisors, which is at most nine times the
mean height of the values (\cref{thm:integral}). For the multiples of the identity on cyclic groups the
summed loss is at least $n\log m/240018$, and no multiple of the mean rational rank of the defects
bounds it (\cref{thm:cyclic}).

\subsection{Main results}\label{sec:intro-results}

The notation is fixed in \cref{sec:defs}; in particular $\rk$ is the dimension of the range, $\rank$
the cardinal rank, $\lS ST$ the logarithm of the size of the image of a matrix $T$ over a
commutative ring $S$, and $\ab G=G/[G,G]$ the abelianisation of a group $G$.

\begin{theorem}\label{thm:groups}
In \textup{(a)} to \textup{(c)}, $G$ is a finite group and $g=\card G$.
\begin{enumerate}[label=(\alph*)]
\item Let $k$ be a field in which $g\ne0$ and $V,W$ finite-dimensional $k$-vector spaces. Then for
every map $F\colon G\to\Hom_k(V,W)$,
\[
g\sum_x\rk(F(x))\le218\sum_x\sum_y\rk(\dfct F(x,y)).
\]
\item Let $S$ be a finite commutative ring in which $g$ is a unit. Then for all finite sets $I,J$ and
every map $F\colon G\to\Mat_{I\times J}(S)$,
\[
g\sum_x\lS S{F(x)}\le152\sum_x\sum_y\lS S{\dfct F(x,y)}.
\]
\item Let $G$ be abelian, written additively, and $S$ a finite commutative ring in which $g$ is a
unit. Then for all finite sets $I,J$ and every map $F\colon G\to\Mat_{I\times J}(S)$,
\begin{equation}\label{eq:pointwise}
g^2\lS S{F(a)}\le24\sum_x\sum_y\lS S{\dfct F(x,y)}+g\sum_x\lS S{\dfct F(x,a)}
\qquad\text{for every }a\in G,
\end{equation}
and
\[
g\sum_x\lS S{F(x)}\le25\sum_x\sum_y\lS S{\dfct F(x,y)}.
\]
Inequality \eqref{eq:pointwise} at a given $a\in G$ holds for every finite commutative ring $S$ in
which some natural number $N>0$ with $Na=0$ is a unit.
\item Let $G$ be a group, $S$ a finite commutative ring, $I,J$ finite sets,
$F\colon G\to\Mat_{I\times J}(S)$ a map and $r\in\R$ with $\lS S{\dfct F(x,y)}\le r$ for all
$x,y\in G$. Then $\lS S{F(x)}\le25r$ for every $x\in G$ and every natural number $N>0$ such that
$x^N=1$ and $N$ is a unit in $S$.
\end{enumerate}
\end{theorem}

In (a) and (b) the group need not be commutative, and no relation between $g$ and the dimensions
of $V$ and $W$ or the sizes of $I$ and $J$ is assumed. In characteristic zero $g\ne0$, and since
$218\le120009$, (a) contains the inequality with the coefficient $120009$ in place of $218$, which is
the result \texttt{R0075} of batch \texttt{B0033} of \cite{clarelab2026math}.
If $F(xy)=F(x)+F(y)$ for all $x,y\in G$, then $F(x)=0$ for every $x\in G$, under the hypotheses of
(b), and for all $k$-vector spaces $V$ and $W$ whenever $g\ne0$ in the field $k$.
Thus \cref{thm:groups} bounds the values of $F$ themselves rather than their distance to an additive
map. Part (d) applies at every $x$ of finite order $\ord(x)$ that is a unit in $S$.
No coefficient below $4$ is possible in (a), (b) and the mean inequality of (c), already for scalar
maps on cyclic groups of odd order; in \eqref{eq:pointwise} the coefficient $24$ cannot be replaced by
a number below $4g/(g+1)$ for these groups when $g\ge3$, and the factor $g$ of the last sum cannot be replaced by
$cg$ with $c<1$. Here $C_{2s+1}$ denotes the additive group $\Zm{(2s+1)}$ written
multiplicatively, and $\ell=\lS{\Zm p}\cdot$; the proof is given in \cref{sec:intro-consequences}.

\begin{corollary}\label{cor:lower-four}
\begin{enumerate}[label=(\alph*)]
\item Let $K\in\R$ be such that for every $s\in\N$ and every map $F\colon C_{2s+1}\to\Hom_\Q(\Q,\Q)$,
$(2s+1)\sum_x\rk(F(x))\le K\sum_x\sum_y\rk(\dfct F(x,y))$. Then $K\ge4$.
\item Let $K\in\R$ be such that for every $s\in\N$, every prime $p>2s+1$ and every map
$F\colon\Zm{(2s+1)}\to\Mat_{\nset1\times\nset1}(\Zm p)$ on the additive group,
$(2s+1)\sum_x\ell(F(x))\le K\sum_x\sum_y\ell(\dfct F(x,y))$. Then $K\ge4$.
\item Let $s\ge1$, $m=2s+1$, $p>m$ a prime and $K\in\R$ such that every map
$F\colon\Zm m\to\Mat_{\nset1\times\nset1}(\Zm p)$ on the additive group satisfies
$m^2\ell(F(1))\le K\sum_x\sum_y\ell(\dfct F(x,y))+m\sum_x\ell(\dfct F(x,1))$. Then $K\ge4m/(m+1)$.
\item For all real numbers $K$ and $c<1$ there are $n\in\N$, a prime $p$ such that $n+1$ is a unit
in $\Zm p$, a map $F\colon\Zm{(n+1)}\to\Mat_{\nset1\times\nset1}(\Zm p)$ on the additive group and
$a\in\Zm{(n+1)}$ with
\[
K\sum_x\sum_y\ell(\dfct F(x,y))+c\,(n+1)\sum_x\ell(\dfct F(x,a))<(n+1)^2\,\ell(F(a)).
\]
\end{enumerate}
\end{corollary}

When the order of the abelianisation is not a unit, no coefficient is possible.

\begin{theorem}\label{thm:obstruction}
Let $G$ be a finite group, $g=\card G$, and $S$ a finite commutative ring in which $\card{\ab G}$ is
not a unit. There is a map $F\colon G\to\Mat_{\nset1\times\nset1}(S)$ such that
\[
C\sum_x\sum_y\lS S{\dfct F(x,y)}<g\sum_x\lS S{F(x)}\qquad\text{for every }C\in\R.
\]
The same holds for a finite abelian group $G$ written additively, with $\dfct F(x,y)=F(x+y)-F(x)-F(y)$,
when $g$ is not a unit in $S$.
\end{theorem}

The map is chosen before $C$, so a single $1\times1$ map defeats every constant. Over a finite field
$k$, $\lS kT=\rk(T)\log\card k$ and $\log\card k>0$, so that \cref{thm:groups}(b), the two
inequalities of \cref{thm:groups}(c) when $g\ne0$ in $k$, \cref{thm:groups}(d) and
\cref{thm:obstruction} hold over $S=k$ with $\rk$ in place of $\lS k\cdot$ throughout and with $153$ in place of $152$ in \cref{thm:groups}(b), a unit of $k$
being a nonzero element.

For an integer matrix $T$ and $q\ge1$, $\Lq qT=\lS{\Zm q}{T\bmod q}$, so that these theorems apply
to the reductions modulo $q$. If $\gcd(q,g)=1$, the means of $\Lq q{F(x)}$ are bounded by $153$
times those of $\Lq q{\dfct F(x,y)}$ without a correction, and by $25$ times, with the pointwise
form, if $G$ is commutative; if $\gcd(q,\card{\ab G})>1$, a single $1\times1$ integer family whose
defects vanish modulo $q$ defeats every constant (\cref{cor:residues}). At an arbitrary prime
power the rational ranks and the determinantal divisors enter; $\Bc pce$ is the local loss of
$F$ at the prime $p$ with coefficient $c>0$ and exponent $e$ defined in \cref{sec:defs}, the
positive part of the mean of $\Lq{p^e}{F(x)}/c$ minus the mean of $\Lq{p^e}{D(x,y)}$.

\begin{theorem}\label{thm:integral}
Let $G$ be a finite group, $g=\card G$, $I$ and $J$ finite sets and $F\colon G\to\MatZ IJ$ a map with
defect $D$. Then
\[
g\sum_x\rQ{F(x)}\le153\sum_x\sum_y\rQ{D(x,y)},
\]
and if $G$ is commutative, then
$g^2\rQ{F(a)}\le24\sum_x\sum_y\rQ{D(x,y)}+g\sum_x\rQ{D(x,a)}$ for every $a\in G$ and
$g\sum_x\rQ{F(x)}\le25\sum_x\sum_y\rQ{D(x,y)}$. Let $c>0$ be a real number with
\[
g\sum_x\rQ{F(x)}\le c\sum_x\sum_y\rQ{D(x,y)}.
\]
\begin{enumerate}[label=(\alph*)]
\item For every prime $p$ and every $e\in\N$,
\[
\Bc pce\le\frac{\bigl(\sum_x\sum_y\vp p{\dv{D(x,y)}}\bigr)\log p}{g^2}.
\]
\item For every finite set $S$ of primes and every $k\colon\N\to\N$,
\[
\sum_{p\in S}\Bc pc{k(p)}\le\frac{\sum_x\sum_y\log\dv{D(x,y)}}{g^2}.
\]
\item The divisors and the heights satisfy
\[
\frac{\sum_x\sum_y\log\dv{D(x,y)}}{g^2}\le\frac{9\sum_x\hgt{F(x)}}g.
\]
\item For every real number $c'\ge153$, and every real number $c'\ge25$ if $G$ is commutative,
$\Bc p{c'}e=0$ for every prime $p$ that does not divide $g$ and every $e\in\N$.
\end{enumerate}
Parts \textup{(a)} and \textup{(b)} hold with $c=120009$, with $c=153$ and, if $G$ is commutative,
with $c=25$.
\end{theorem}

The multiples of the identity on a cyclic group attain the bounds in order of magnitude, and they
show that the valuations cannot be replaced by the rational ranks.

\begin{theorem}\label{thm:cyclic}
\begin{enumerate}[label=(\alph*)]
\item Let $m,n\in\N$ with $m\ge1$, let $F\colon\Zm m\to\MatZ{\nset n}{\nset n}$, $F(x)=\rep xI_n$, on
the additive group $\Zm m$, with defect $D$, and form the local losses with $g=m$. Then
\[
\frac{n\log m}{240018}\le\sum_{p\mid m}\Bc p{120009}{\vp pm},\qquad
\frac{\sum_x\sum_y\log\dv{D(x,y)}}{m^2}=\frac{m-1}{2m}\,n\log m,
\]
\[
\frac{\sum_x\hgt{F(x)}}m\le n\log m,\qquad
\frac{\sum_x\sum_y\rQ{D(x,y)}}{m^2}=\frac{m-1}{2m}\,n,
\]
the sum running over the primes $p$ dividing $m$.
\item There is no real number $C_0$ with the following property: for all $m,n\in\N$ with $m\ge2$ and
$n\ge1$, every map $F\colon\Zm m\to\MatZ{\nset n}{\nset n}$ on the additive group $\Zm m$ with
defect $D$, every finite set $S$ of primes and every $k\colon\N\to\N$, the local losses formed with
$g=m$ satisfy
\[
\sum_{p\in S}\Bc p{120009}{k(p)}\le C_0\,\frac{\sum_x\sum_y\rQ{D(x,y)}}{m^2}.
\]
\end{enumerate}
\end{theorem}

For $m=1$ or $n=0$ the four bounds of (a) are $0$.
With \cref{thm:integral}(b),(c) for $c=120009$, (a) gives
\[
\frac{n\log m}{240018}\le\sum_{p\mid m}\Bc p{120009}{\vp pm}\le\frac{m-1}{2m}\,n\log m
\le\frac{9\sum_x\hgt{F(x)}}m\le9\,n\log m,
\]
so that for $m\ge2$ and $n\ge1$ the summed loss, the mean logarithm of the divisors and the mean
height of the cyclic family have the order $n\log m$; in particular
$\sum_x\hgt{F(x)}/m\ge(m-1)\,n\log m/(18m)$ for every $m\ge1$ and every $n$.

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

On the integers, batch \texttt{B0033} of \cite{clarelab2026math} proves, as its result
\texttt{R0074}, that for every field $k$ of characteristic zero, all $k$-vector spaces $L,M$, every
$r\in\N$ and every map $f\colon\Z\to\Hom_k(L,M)$ with $\rank(\dfct f(a,b))\le r$ for all $a,b\in\Z$,
\[
\rank\bigl(f(j)-jf(1)\bigr)\le20000\,r\qquad\text{for every }j\in\Z.
\]
This answers the question of Kazhdan and Ziegler for $\Z$ and $\C$ and
\cite[Question~1.1]{DESTV2024} with the matrix $f(1)$ in the place of $g$ and
$C(c)=20000c$.
Over every field $k$ the same holds with $76r$ in place of $20000r$ \cite[Theorem~1.4, p.~4]{LiPrism},
the result \texttt{R0160} of batch \texttt{B0074} of \cite{clarelab2026B0074}.
For diagonal matrices, through the isometric embedding $\operatorname{diag}$ of $\C^n$ with the Hamming weight into
$\Mn n$ with the rank, Draisma, Eggermont, Seynnaeve, Tairi and Ventura prove
$w_H(f(x)-xf(1))\le28c$ for every map $f\colon\Z\to\Q^n$ whose defects have Hamming weight at most
$c$, and the same bound with $\Q$ replaced by any torsion-free abelian group \cite[Remark~1.4,
Theorem~1.6 and Corollary~1.8, p.~844]{DESTV2024}. For symmetric matrices over a field of
characteristic zero and $r=1$, Seynnaeve, Tairi and Vargas prove that there is a symmetric matrix
$A$, chosen for the family, with $\rank(f(x)-xA)\le2$ for all $x$
\cite[Theorem~1.5, p.~1]{SeynnaeveTairiVargas2023}. This paper studies the implications between
mean bounds on cyclic groups and bounds on $\Z$ with a prescribed slope (\cref{sec:reduction}).

The scalar antecedents of \cref{thm:groups} include the following homomorphism-testing and
Hamming-weight estimates. For a finite abelian group and values in an abelian group without
nontrivial finite subgroups, Blum, Luby and Rubinfeld prove that the probability that two
independent uniform arguments are a nonadditive pair of their discrepancy is at least $2/9$ times the
probability that the discrepancy is nonzero \cite[Theorem~3, p.~18]{BLR1993}. Draisma, Eggermont,
Seynnaeve, Tairi and Ventura bound from below the number of ordered nonadditive pairs of a map from a
finite abelian group to a torsion-free abelian group with a given number of zeros
\cite[Proposition~2.1, p.~846]{DESTV2024}, and they state that the centred lift of $\Zm{(2s+1)}$ to
$\{-s,\dots,s\}$ has exactly $s(s+1)$ ordered nonadditive pairs \cite[Remark~2.2, p.~847]{DESTV2024};
the proof of \cref{cor:lower-four} uses this lift.
Ben-Or, Coppersmith, Luby and Rubinfeld prove that a map $f$ between finite groups whose
multiplicativity fails with probability $\delta<2/9$ agrees with a homomorphism outside a fraction at
most $(3-\sqrt{9-24\delta})/12$, the homomorphism being the most frequent value of $f(ax)f(x)^{-1}$
\cite[\S2, Theorem~1 and the construction after it, p.~3]{BCLR2008}. The selection of
\cref{lem:transfer} also uses the translate differences $F(hx)-F(x)$, but it takes one minimising the
total distance to the others and needs no bound on the defect.

In matching characteristic the known statements fit a map of a different kind. For a symmetric set
$A\subseteq\mathbb F_p^n$, a map from $A$ to the symmetric matrices over $\mathbb F_p$ and
$\delta\in(0,1]$ such that at least $\delta p^{2n}$ ordered pairs $(x,y)$ have $x,y,x+y\in A$ and
defect of rank at most $r$, Green and Peluse obtain an affine-linear map into the $n\times n$
matrices within rank $O(r+\log(2/\delta))$ on a subset of $A$ of size at least
$\delta^{O(1)}p^{n-O(r)}$, the implied constants depending on $p$
\cite[Proposition~1.2, p.~2]{GreenPeluse}. For a finite $\mathbb F_p$-vector space $G$ with $p\ge5$
and matrices over a field containing $\mathbb F_p$ there is an additive family $T$ with
$\E_h\rank(P(h)-T(h))\le C\,\E_{a,b}\rank(P(a)+P(b)-P(a+b))$ for an absolute constant $C$
\cite[Lemma~A.1, p.~26]{AnonymousHexagon2612.01742}; Arisan proves such a fit for every prime $p$
and matrices over $\mathbb F_p$ multilinear in $l\ge0$ further blocks of variables, with a constant
depending on $l$ \cite[Lemma~A.1, p.~82]{Arisan2026}; for maps
$\mathbb F_p^n\to\mathbb F_p^{n_1\times n_2}$ a linear fit in mean rank with the constant $10^7$ is
given in \cite[Theorem~1.3, p.~2]{Claude2026U4}, and a linear fit within rank $(2\cdot10^7+1)r$ at
every point when all defects have rank at most $r$ in \cite[Corollary~7.5, p.~16]{Claude2026U4}.
These conclusions are an affine fit on a subset, an additive fit in mean rank and a linear fit, for a
vector space over $\mathbb F_p$ as source and coefficients of characteristic $p$.
\Cref{thm:groups}(a),(b) have an arbitrary finite group as source and coefficients in which its order
is nonzero or a unit, where the only additive map is zero, so that they bound the values themselves.

The proof of \cref{thm:groups}(a) in \cref{sec:selection} combines the selection of batch
\texttt{B0033} with the rank certificate of \cite[Theorem~7.8]{LiPrism}: for a matrix family on $\Zm N$
over a field in which $N\ne0$ whose defects have rank at most $r$ that paper obtains
$\rank(F(x))\le37r$ \cite[Proposition~8.10, p.~27]{LiPrism}, and the certificate, applied to the
normalised map with $B(1)=0$, gives $36$. The proofs of \cref{thm:groups}(b) to (d)
in \cref{sec:prism,sec:selection} use the prism inputs of batch \texttt{B0074} of
\cite{clarelab2026B0074}, cited there at their use, with another orientation of the prism and the
count of image sizes of \cref{sec:images}. Parts (a) to (c) of \cref{thm:integral} for $c=120009$
and \cref{thm:cyclic} are results of batch \texttt{B0091} of \cite{clarelab2026math}; the
rational-rank inequalities with $153$, $24$ and $25$ in \cref{thm:integral}, and with them parts (a)
and (b) for $c=153$ and $c=25$ and part (d), come from \cref{thm:groups}(b),(c) through
\cref{cor:residues}.

The main argument of this paper is a balanced orientation of the prism and a cancellation estimate
for logarithmic image sizes over finite commutative rings, obtained through spectral projections
(\cref{lem:orientation,prop:cancellation}).
It gives the pointwise estimate on finite abelian groups and, by cyclic restriction and
mean-to-uniform selection, the mean estimate on arbitrary finite groups whose order is a unit
(\cref{thm:groups}(b),(c)).
The arithmetic estimate for integer matrices combines these rational rank estimates with
determinantal divisors and the height (\cref{thm:integral}).

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:images} collects the facts on image sizes over a finite commutative ring: the splitting
into local factors, the Kronecker counts over a finite free extension, the principal root of unity of
a cyclotomic extension and the spectral projections. \Cref{sec:prism} orients the prism so that every
vertex has balanced incoming and outgoing edges. The construction assigns a matrix to each edge; at
every vertex the matrices of the two incoming edges commute, as do those of the two outgoing edges,
and their products satisfy the prescribed vertex relations.
The vertex identity gives a cancellation inequality with one extra outgoing pair at $0$; averaging
over the circulations gives the pointwise estimate of \cref{thm:groups}(c), and its application to
the cyclic group generated by an element gives part (d).
\Cref{sec:selection} proves the selection lemma (\cref{lem:transfer}): for every $h\in G$ it takes a
translate difference $F(hx_h)-F(x_h)$ that minimises the total distance to the other differences
$F(hx)-F(x)$; the resulting map $B$ vanishes at $1$, has uniformly small defects and is close to $F$
in mean, so that a uniform bound $C$ for such maps gives the mean coefficient $6C+3$, and $6C+2$
for the rank and the logarithmic image size, which vanish at $0$. The cyclic
restriction gives $C=25$ over finite commutative rings, hence $152$, and the rank certificate on the
standard prism gives $C=36$ over fields (\cref{lem:normalized-field}), hence $218$; the section ends
with the scalar map of \cref{lem:scalar-failure}, the proof of \cref{thm:obstruction} and the
coefficient $\card G^2$ for a fixed group $G$ whose abelianisation has unit order
(\cref{lem:unit-abelianization}).

\Cref{sec:arithmetic} proves the integral statements. The Smith formula (\cref{prop:smith}) compares
the image size modulo $p^e$ with the rational rank and with $\dv T$, \cref{lem:minor-height} bounds
$\log\dv T$ by the height, and \cref{lem:three-terms} bounds the height of a defect by its three
terms. A mean rank bound over $\Q$, applied to the rational ranks, then gives \cref{thm:integral}.
For the cyclic family the defect is zero on the pairs without carry and equals $-mI_n$ on the pairs
with carry; on the latter it has rational rank $n$, although it vanishes modulo every divisor of $m$.
This gives \cref{thm:cyclic}. \Cref{sec:reduction} proves \cref{cor:lower-four} and the statements on
maps on $\Z$ and $\Z^d$, among them the passage from a mean bound on cyclic groups to a bound on $\Z$
with a prescribed slope. \Cref{sec:open} lists open questions, and \cref{app:lean} lists the
declarations of every numbered statement.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0033}{\texttt{B0033}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revB/batches/B0091}{\texttt{B0091}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revC/batches/B0160}{\texttt{B0160}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where batch \texttt{B0160} contains in its
directory \path{batches/B0160/B0074} unchanged copies of the files of batch \texttt{B0074} of
\cite{clarelab2026B0074} that it uses; and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0030/lean}{\texttt{papers/P0030/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0030/lean-integral}{\texttt{papers/P0030/lean-integral}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0030/lean-images}{\texttt{papers/P0030/lean-images}}
of \cite{li2026math}, which restate these results and prove the further statements; the first of
them uses batches \texttt{B0033} and \texttt{B0074}, the second batches \texttt{B0091} and
\texttt{B0160}, and the third batch \texttt{B0160}. Part (a) of \cref{thm:groups} with $219$ in
place of $218$ is the result \texttt{R0392} of batch \texttt{B0160}, part (b) with $153$ in place of
$152$ the first part of its result \texttt{R0390}, part
(c) without its last sentence the first part of its result \texttt{R0389}, and part (d) its result
\texttt{R0391}. \Cref{thm:obstruction} consists of the second parts of \texttt{R0390} and
\texttt{R0389}. Part (a) of \cref{thm:integral} for $c=120009$ and part (c) are the result
\texttt{R0210} of batch \texttt{B0091}, and part (b) for $c=120009$ is its declaration
\texttt{sum\_le\_log\_determinantalDivisor}. Part (a) of \cref{thm:cyclic} is the result
\texttt{R0211} of batch \texttt{B0091}, and part (b) its declaration
\texttt{integral\_near\_additive\_no\_rank\_bound}. The result \texttt{R0075} of batch \texttt{B0033}
is cited after \cref{thm:groups}, and its result \texttt{R0074} in \cref{sec:intro-earlier}.
\Cref{app:lean} lists the declarations of every numbered statement.

\subsection{Notation}\label{sec:defs}

This subsection fixes the notation of the statements; further notation is introduced where it is
used.

The natural numbers $\N$ contain $0$, and $\nset s=\{0,1,\dots,s-1\}$ for
$s\in\N$. For $a,b\in\N$, $\fl{a/b}$ is the quotient of $a$ by $b$ in $\N$, with $\fl{a/0}=0$, and
for real $x$ we put $x/0=0$. The logarithm is the natural logarithm, extended by $\log0=0$ and
$\log x=\log\abs x$ for $x<0$. For a set $X$, $\card X$ is its number of elements if $X$ is finite
and $\card X=0$ otherwise. The greatest common divisor of a finite set of integers is nonnegative,
and that of the empty set is $0$. For $m\ge1$ and $x\in\Zm m$, $\rep x\in\{0,\dots,m-1\}$ is the
least nonnegative representative. Sums $\sum_x$ and averages $\E_x$, $\E_{x,y}$ without a range run
over the whole of the indicated finite set. A finite group need not be commutative; a group written
with $+$ is called additive; $\ord(x)$ is the order of an element $x$; and $\ab G=G/[G,G]$ is the
abelianisation of $G$. An integer $n$ is a unit in a ring $S$ if $n\cdot1_S$ is invertible in $S$.

For sets $I,J$ with $J$ finite and a commutative ring $R$, $\Mat_{I\times J}(R)$ is
the set of families $T=(T(i,j))_{i\in I,j\in J}$ in $R$, acting on columns:
$(Tv)(i)=\sum_jT(i,j)v(j)$ for $v\in R^J$. For maps $e\colon\nset s\to I$ and
$f\colon\nset s\to J$, $\sub Tef=(T(e(a),f(b)))_{a,b\in\nset s}$, and the determinant of the empty
matrix is $1$. For a ring homomorphism $\varphi\colon R\to R'$, $T^\varphi$ is obtained by applying
$\varphi$ to every entry; for an integer matrix $T$, $T\bmod q$, $T_\Q$ and $T_\R$ are its images
over $\Zm q$, $\Q$ and $\R$, where $\Zm0=\Z$. We write $T^t$ for the transpose, $I_J$ for the
identity matrix on $J$, $I_n=I_{\nset n}$ and $\Mn n=\Mat_{\nset n\times\nset n}(\C)$.

For a group $G$, an additive group $A$ and a map
$F\colon G\to A$, the \emph{defect} of $F$ is $\dfct F(x,y)=F(xy)-F(x)-F(y)$, read as
$F(x+y)-F(x)-F(y)$ when $G$ is additive, as for $\Z$, $\Zm m$ and $\Z^d$. For a field $k$ and a
$k$-linear map $f\colon V\to W$, $\rank(f)$ is the dimension of $f(V)$, a cardinal number, and if
$W$ is finite-dimensional, $\rk(f)\in\N$ is the same dimension; for a matrix $T$ over $k$ with
finitely many columns, $\rk(T)$ is the dimension of the range of $v\mapsto Tv$. For
$j\in\Z$, $jf$ is the integer multiple of $f$ in the additive group $\Hom_k(V,W)$. For a commutative
ring $S$, a set $I$, a finite set $J$ and $T\in\Mat_{I\times J}(S)$, the \emph{logarithmic image
size} is
\[
\lS ST=\log\card{\{Tv:v\in S^J\}}.
\]

Let $I,J$ be finite sets and $T\in\MatZ IJ$. Its \emph{rational rank} is
$\rQ T=\rk(T_\Q)$. For $q\in\N$, $\Nq qT$ is the number of elements of the range of the map
$(\Zm q)^J\to(\Zm q)^I$ defined by $T\bmod q$, and $\Lq qT=\log\Nq qT$. For $s\in\N$, $\dvs sT$ is
the greatest common divisor of the integers $\det\sub Tef$ over all injective
$e\colon\nset s\to I$ and $f\colon\nset s\to J$, and $\dv T=\dvs{\rQ T}T$ is the
\emph{determinantal divisor}. The \emph{height} is
$\hgt T=\tfrac12\log\det(I_J+T_\R^{\,t}T_\R)$. For $p\in\N$ and $a\in\Z$, $\vp pa\in\N$ is the
exponent of $p$ in the prime factorisation of $\abs a$, and $\vp pa=0$ if $p$ is not a prime or
$a=0$.

Let $G$ be a finite group, $g=\card G$, $I,J$ finite sets and
$F\colon G\to\MatZ IJ$ a map with defect $D=\dfct F$. For a real number $c>0$ and $p,e\in\N$ the
\emph{local loss} of $F$ at $p$ with coefficient $c$ and exponent $e$ is
\[
\Bc pce=\max\Bigl(0,\ \frac{\sum_x\Lq{p^e}{F(x)}}{c\,g}-\frac{\sum_x\sum_y\Lq{p^e}{D(x,y)}}{g^2}\Bigr).
\]
For $m\ge1$ and $n\in\N$, the \emph{cyclic family} of size $n$ on $\Zm m$ is the map
$F\colon\Zm m\to\MatZ{\nset n}{\nset n}$, $F(x)=\rep x\,I_n$, on the additive group $\Zm m$, so
that $g=m$.

\section{Image sizes over finite commutative rings}\label{sec:images}

This section collects the facts on image sizes over finite commutative rings and the calculus of
spectral idempotents of a principal root of unity on which the proofs of \cref{thm:groups} in
\cref{sec:prism,sec:selection} rest. Throughout, $\lS ST$ is the logarithmic image size of
\cref{sec:defs}; the set of row indices of a matrix may be infinite, while the set of column indices
is finite.

We use the following standard facts. If $\sigma\colon V\to X$ is surjective, $f\colon X\to Y$ is a
map and $\tau\colon Y\to Z$ is injective, then $\tau(f(\sigma(V)))$ and $f(X)$ have the same number
of elements. Let $S$ be a commutative ring, $I$ a set and $J$ a finite set. For
$T\in\Mat_{I\times J}(S)$ one has $\lS ST\ge0$, $\lS S{-T}=\lS ST$, since $(-T)v=T(-v)$, and
$\lS S0=0$. If $S$ is finite, the image $\{Tv:v\in S^J\}$ is finite and contains $0$; since
$(X+Y)v=Xv+Yv$, the image of $X+Y$ has at most $\card{\{Xv\}}\cdot\card{\{Yv\}}$ elements, so that
\[
\lS S{X+Y}\le\lS SX+\lS SY,\qquad\lS S{X-Y}\le\lS SX+\lS SY,\qquad
\lS S{\textstyle\sum_\lambda X_\lambda}\le\textstyle\sum_\lambda\lS S{X_\lambda}
\]
for $X,Y\in\Mat_{I\times J}(S)$ and every finite family $(X_\lambda)_\lambda$ in
$\Mat_{I\times J}(S)$.

\begin{lemma}[Finite products]\label{lem:product}
\begin{enumerate}[label=(\alph*)]
\item Every finite commutative ring $S$ is isomorphic to a product $\prod_{\lambda\in\Lambda}S_\lambda$
of finite commutative local rings $S_\lambda$ over a finite set $\Lambda$.
\item Let $S$ be a commutative ring, $\Lambda$ a finite set, $(S_\lambda)_{\lambda\in\Lambda}$ a
family of finite commutative rings and $e\colon S\to\prod_{\lambda\in\Lambda}S_\lambda$ a ring
isomorphism, and let $e_\lambda\colon S\to S_\lambda$ be its component at $\lambda$. Let $I$ be a set
and $J$ a finite set. For $X,Y,Z\in\Mat_{I\times J}(S)$,
\[
\lS SX=\sum_{\lambda\in\Lambda}\lS{S_\lambda}{X^{e_\lambda}},\qquad
\lS S{X-Y-Z}=\sum_{\lambda\in\Lambda}\lS{S_\lambda}{X^{e_\lambda}-Y^{e_\lambda}-Z^{e_\lambda}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A finite ring is Artinian, so it has finitely many maximal ideals and the canonical map to the
product of its localisations at them is an isomorphism, by the structure theorem for commutative
Artinian rings (\texttt{MaximalSpectrum.toPiLocalizationEquiv} of Mathlib). Each factor is local,
and finite as the image of $S$ under a surjection. The zero ring has no maximal ideal and is the
empty product.

(b) Put $X_\lambda=X^{e_\lambda}$. Since every $e_\lambda$ is a ring homomorphism,
$e_\lambda((Xv)(i))=(X_\lambda\sigma(v)_\lambda)(i)$ with $\sigma(v)_\lambda=e_\lambda\circ v$. Hence
$v\mapsto Xv$ is the composite of the surjection $\sigma\colon S^J\to\prod_\lambda S_\lambda^J$, the
map $(u_\lambda)_\lambda\mapsto(X_\lambda u_\lambda)_\lambda$, whose image is the product of the
images of the $X_\lambda$, and the injection
$\kappa\colon\prod_\lambda S_\lambda^I\to S^I$, $\kappa(p)(i)=e^{-1}((p_\lambda(i))_\lambda)$. By
the first standard fact the image of $X$ has $\prod_\lambda\card{\{X_\lambda u\}}$ elements, a
product of positive numbers, and taking logarithms gives the first identity. Since $e_\lambda$ is
additive, $(X-Y-Z)^{e_\lambda}=X^{e_\lambda}-Y^{e_\lambda}-Z^{e_\lambda}$, and the first identity
for $X-Y-Z$ gives the second.
\end{proof}

Let $S$ be a commutative ring, $K$ a commutative $S$-algebra with structure map $\iota\colon S\to K$
and $E$ a finite set. For $P\in\Mat_{E\times E}(K)$ the map $v\mapsto Pv$ is $S$-linear on $K^E$,
and $d_S(P)\in\N$ is the rank of its image $P(K^E)$ as an $S$-module, that is, the supremum of the
cardinalities of $S$-linearly independent subsets of $P(K^E)$ if it is finite and $0$ otherwise;
$W_0=d_S(I_E)$. For sets $I,J$, where $\Mat_{I\times J}(K)$ denotes all families
$(T(i,j))_{i\in I,j\in J}$ also when $J$ is infinite, the Kronecker product of
$P\in\Mat_{E\times E}(K)$ and $T\in\Mat_{I\times J}(K)$ is the matrix with rows indexed by
$E\times I$, columns by $E\times J$ and entries
$(P\otimes T)((x,i),(e,j))=P(x,e)\,T(i,j)$. For $u\in K^{E\times J}$ and $j\in J$ the column
$u_{\cdot j}\in K^E$ is $u_{\cdot j}(e)=u(e,j)$.

\begin{lemma}[Idempotent images and Kronecker products]\label{lem:kronecker}
Let $S$, $K$, $\iota$ and $E$ be as above.
\begin{enumerate}[label=(\alph*)]
\item For $P\in\Mat_{E\times E}(K)$, a set $I$, a finite set $J$, $T\in\Mat_{I\times J}(S)$,
$u\in K^{E\times J}$, $x\in E$ and $i\in I$,
\[
\bigl((P\otimes T^\iota)u\bigr)(x,i)=\sum_{j\in J}\iota(T(i,j))\,(Pu_{\cdot j})(x).
\]
\item For a commutative ring $R$, a set $I$, a finite set $J$, $T\in\Mat_{I\times J}(R)$ and
$w\in\N$, the map $(R^J)^{\nset w}\to(R^I)^{\nset w}$, $(t_a)_a\mapsto(Tt_a)_a$, has an image with
$\card{\{Tv:v\in R^J\}}^w$ elements.
\end{enumerate}
Let moreover $S$ be local and $K$ free and finitely generated as an $S$-module.
\begin{enumerate}[label=(\alph*),resume]
\item If $P\in\Mat_{E\times E}(K)$ satisfies $P^2=P$, then $P(K^E)$ is a free $S$-module and
$\card{P(K^E)}=\card S^{d_S(P)}$.
\item If $P\in\Mat_{E\times E}(K)$ satisfies $P^2=P$, then for finite sets $I,J$ and every
$T\in\Mat_{I\times J}(S)$,
\[
\card{\{(P\otimes T^\iota)u:u\in K^{E\times J}\}}=\card{\{Tv:v\in S^J\}}^{d_S(P)},\qquad
\lS K{P\otimes T^\iota}=d_S(P)\,\lS ST.
\]
\item $\card{K^E}=\card S^{W_0}$, and $W_0>0$ if $E$ is nonempty and $K$ is finite and nontrivial.
\item Let $S$ and $K$ be finite, $\Lambda$ a finite set and $(P_\lambda)_{\lambda\in\Lambda}$ a
family in $\Mat_{E\times E}(K)$ with $P_\lambda P_\mu=P_\lambda$ for $\lambda=\mu$ and
$P_\lambda P_\mu=0$ for $\lambda\ne\mu$. Then $\sum_{\lambda\in\Lambda}d_S(P_\lambda)\le W_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expand the Kronecker product and interchange the two finite sums. (b) The image is the product
of $w$ copies of $\{Tv:v\in R^J\}$.

(c) Since $P^2=P$, the image $M=P(K^E)$ is a direct summand of the free and finitely generated
$S$-module $K^E$, hence finitely generated and projective, hence flat and so free over the local ring $S$
(\texttt{Module.free\_of\_flat\_of\_isLocalRing} of Mathlib). A basis has $d_S(P)$ elements, and the
coordinates give a bijection $M\to S^{d_S(P)}$.

(d) Let $d=d_S(P)$, let $(b_a)_{a\in\nset d}$ be a basis of $M=P(K^E)$ and $c_a\colon M\to S$ the
coordinates. By (a),
$(P\otimes T^\iota)u=\kappa\bigl((T\sigma(u)_a)_{a\in\nset d}\bigr)$ with
$\sigma(u)_a(j)=c_a(Pu_{\cdot j})$ and $\kappa(y)(e,i)=(\sum_ay_a(i)\,b_a)(e)$. The map
$\sigma\colon K^{E\times J}\to(S^J)^{\nset d}$ is surjective, since every element of $M$ is some
$Pv$, and $\kappa\colon(S^I)^{\nset d}\to K^{E\times I}$ is injective by the linear independence of
the basis. The first standard fact and (b) give the count, and $\log(n^d)=d\log n$ the identity.

(e) Apply (c) to $P=I_E$, whose image is $K^E$; if $K^E$ is finite with more than one element,
$W_0\ne0$.

(f) The map $\prod_\lambda P_\lambda(K^E)\to K^E$, $(y_\lambda)_\lambda\mapsto\sum_\lambda y_\lambda$,
is injective, since $P_\mu$ maps the sum to $y_\mu$. By (c) and (e),
$\card S^{\sum_\lambda d_S(P_\lambda)}\le\card S^{W_0}$, and $\card S\ge2$ for the local ring $S$.
\end{proof}

For $N\in\N$ let $\Phi_N\in\Z[X]$ be the $N$-th cyclotomic polynomial, with $\Phi_0=1$, and write
$\Phi_N$ also for its image in $S[X]$ over a commutative ring $S$.

\begin{lemma}[A principal root of unity]\label{lem:cyclotomic}
Let $N\in\N$. An element $\zeta$ of a commutative ring $K$ is a \emph{principal $N$-th root of
unity} if $\zeta^N=1$ and $\sum_{t=0}^{N-1}(\zeta^c)^t=0$ for every $c\in\N$ with $0<c<N$.
\begin{enumerate}[label=(\alph*)]
\item For $c\in\N$ with $0<c<N$, $\Phi_N$ divides $\sum_{t=0}^{N-1}(X^c)^t$ in $\Q[X]$ and in
$\Z[X]$.
\item Let $S$ be a commutative ring and $K=S[X]/(\Phi_N)$. The class $\zeta$ of $X$ is a principal
$N$-th root of unity in $K$, and $K$ is a free and finitely generated $S$-module. If $S$ is finite,
then $K$ is finite. If $S$ is nontrivial and $N>0$, then $K$ is nontrivial.
\item Let $S$ be a commutative ring and $g\in S[X]$. If $N$ is a unit in $S$, then $N$ is a unit in
$S[X]/(g)$.
\item Let $N\ge1$ and let $\zeta$ be a principal $N$-th root of unity in a commutative ring $K$.
For $a\in\Zm N$,
\[
\sum_{i\in\Zm N}\zeta^{\rep{ia}}=\begin{cases}N&\text{if }a=0,\\0&\text{if }a\ne0.\end{cases}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In $\Q[X]$ the product of the geometric sum and $X^c-1$ is $X^{cN}-1=\prod_{d\mid cN}\Phi_d$,
which has the factor $\Phi_N$, while $X^c-1=\prod_{d\mid c}\Phi_d$ has only factors with $d<N$ and is
therefore coprime to $\Phi_N$. Since $\Phi_N$ is monic, divisibility in $\Q[X]$ of a polynomial with
integer coefficients gives divisibility in $\Z[X]$.

(b) The divisibilities $\Phi_N\mid X^N-1$ and (a), mapped to $S[X]$, give $\zeta^N=1$ and
$\sum_{t=0}^{N-1}(\zeta^c)^t=0$ for $0<c<N$. If $S$ is the zero ring, then $K$ is the zero ring,
hence is finite and free as an $S$-module. Assume henceforth that $S\ne0$. For $N=0$, the
polynomial is $1$, the quotient is zero, and the empty family is a basis. For $N>0$, the polynomial
is monic of degree $\varphi(N)>0$, so the residue classes of $1,X,\dots,X^{\varphi(N)-1}$ form a
basis, and the quotient is nontrivial. In all cases a finite basis exists, so $K$ is finite when
$S$ is.

(c) The structure map $S\to S[X]/(g)$ is a ring homomorphism and maps $N$ to $N$.

(d) For $x$ with $x^N=1$ and $a,b\in\Zm N$ one has $x^{\rep{a+b}}=x^{\rep a}x^{\rep b}$ and
$x^{\rep{ab}}=(x^{\rep b})^{\rep a}$, and $j\mapsto\rep j$ is a bijection from $\Zm N$ onto
$\{0,\dots,N-1\}$. Hence the sum is $\sum_{t=0}^{N-1}(\zeta^{\rep a})^t$, which is $N$ for $a=0$ and
$0$ for $a\ne0$, as then $0<\rep a<N$.
\end{proof}

Let $K$ be a commutative ring, $N\ge1$, $w,\zeta\in K$ and $A$ a ring, not necessarily commutative,
that is a $K$-algebra. For $X\in A$ and $j\in\Zm N$ the \emph{spectral idempotent} is
$P_j(X)=w\sum_{i\in\Zm N}\zeta^{\rep{-ij}}X^{\rep i}$. For $A=\Mat_{E\times E}(K)$ with $E$ finite,
$X,Y\in A$, sets $I,J$ and families $G\colon\Zm N\to\Mat_{I\times J}(K)$ and
$H\colon(\Zm N)^2\to\Mat_{I\times J}(K)$ we put
\[
\mathcal E_X(G)=\sum_{j\in\Zm N}P_j(X)\otimes G(j),\qquad Q_{ij}=P_i(X)P_j(Y),\qquad
\mathcal P_{X,Y}(H)=\sum_{(i,j)\in(\Zm N)^2}Q_{ij}\otimes H(i,j).
\]

\begin{lemma}[Spectral calculus]\label{lem:spectral}
Let $K,N,w,\zeta,A$ be as above and $X,Y\in A$.
\begin{enumerate}[label=(\alph*)]
\item If $\zeta$ is a principal $N$-th root of unity and $wN=1$, then $\sum_{j\in\Zm N}P_j(X)=1$.
If moreover $X^N=1$, then for all $j,l,t\in\Zm N$
\[
P_j(X)P_l(X)=\begin{cases}P_j(X)&\text{if }j=l,\\0&\text{if }j\ne l,\end{cases}\qquad
X^{\rep t}=\sum_{j\in\Zm N}\zeta^{\rep{tj}}P_j(X).
\]
\item If $XY=YX$, then $P_j(X)P_l(Y)=P_l(Y)P_j(X)$ for all $j,l\in\Zm N$. If moreover $\zeta$ is a
principal $N$-th root of unity, $wN=1$ and $X^N=Y^N=1$, then
$P_s(XY)=\sum_{i+j=s}P_i(X)P_j(Y)$ for every $s\in\Zm N$, the sum running over
$(i,j)\in(\Zm N)^2$.
\end{enumerate}
In (c) to (g), $A=\Mat_{E\times E}(K)$ for a finite set $E$, and $I,J$ are sets.
\begin{enumerate}[label=(\alph*),resume]
\item For $H,H'\colon(\Zm N)^2\to\Mat_{I\times J}(K)$,
$\mathcal P_{X,Y}(H\pm H')=\mathcal P_{X,Y}(H)\pm\mathcal P_{X,Y}(H')$.
\item Let $\zeta$ be a principal $N$-th root of unity and $wN=1$. For
$G\colon\Zm N\to\Mat_{I\times J}(K)$ and $M\in\Mat_{I\times J}(K)$,
\[
\mathcal E_X(G)=\mathcal P_{X,Y}\bigl((i,j)\mapsto G(i)\bigr),\qquad
\mathcal E_Y(G)=\mathcal P_{X,Y}\bigl((i,j)\mapsto G(j)\bigr),\qquad
\mathcal P_{X,Y}\bigl((i,j)\mapsto M\bigr)=I_E\otimes M.
\]
\item Let $\zeta$ be a principal $N$-th root of unity, $wN=1$, $XY=YX$ and $X^N=Y^N=I_E$. Then
$Q_{ij}Q_{kl}=Q_{ij}$ if $(i,j)=(k,l)$ and $Q_{ij}Q_{kl}=0$ otherwise, and for
$G\colon\Zm N\to\Mat_{I\times J}(K)$
\[
\mathcal P_{X,Y}\bigl((i,j)\mapsto G(i+j)\bigr)=\mathcal E_{XY}(G).
\]
\item Let $\zeta$ be a principal $N$-th root of unity. Then $(\zeta^{\rep c}I_E)^N=I_E$ for every
$c\in\Zm N$. If moreover $wN=1$ and $Y^N=I_E$, then for $c\in\Zm N$ and
$G\colon\Zm N\to\Mat_{I\times J}(K)$
\[
\mathcal E_{(\zeta^{\rep c}I_E)Y}(G)=\mathcal E_Y\bigl(s\mapsto G(s+c)\bigr).
\]
\item Let $S$ be a local commutative ring, let $K$ be a commutative $S$-algebra with structure map
$\iota$ that is free and finitely generated as an $S$-module and a finite set, let $I,J$ be finite,
and let $\zeta$ be a principal $N$-th root of unity, $wN=1$, $XY=YX$ and $X^N=Y^N=I_E$. Put
$\lambda_{X,Y}(i,j)=d_S(Q_{ij})$. For every $H\colon(\Zm N)^2\to\Mat_{I\times J}(S)$,
\[
\lS K{\mathcal P_{X,Y}\bigl((i,j)\mapsto H(i,j)^\iota\bigr)}\le
\sum_{(i,j)\in(\Zm N)^2}\lambda_{X,Y}(i,j)\,\lS S{H(i,j)},
\]
and if $S$ is finite, then $\sum_{(i,j)\in(\Zm N)^2}\lambda_{X,Y}(i,j)=W_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For elements with $N$-th power $1$ we use the exponent rules of the proof of
\cref{lem:cyclotomic}(d), and \cref{lem:cyclotomic}(d) itself, without further mention.

(a) Interchanging the sums, $\sum_jP_j(X)=w\sum_i\bigl(\sum_j\zeta^{\rep{j(-i)}}\bigr)X^{\rep i}=wN\,1=1$.
If $X^N=1$, the substitution $i'=t+i$ in the definition gives
$X^{\rep t}P_j(X)=\zeta^{\rep{tj}}P_j(X)$. Hence
$P_j(X)P_l(X)=w\bigl(\sum_i\zeta^{\rep{i(l-j)}}\bigr)P_l(X)$, which is $P_l(X)$ for $j=l$ and $0$
otherwise, and multiplying $\sum_jP_j(X)=1$ by $X^{\rep t}$ gives the expansion of $X^{\rep t}$.

(b) $P_j(X)$ is a linear combination of powers of $X$ and $P_l(Y)$ one of powers of $Y$. If moreover
$X^N=Y^N=1$, then by (a) $(XY)^{\rep i}=X^{\rep i}Y^{\rep i}=\sum_{p,q}\zeta^{\rep{ip}}\zeta^{\rep{iq}}P_p(X)P_q(Y)$;
inserted into $P_s(XY)$, the coefficient of $P_p(X)P_q(Y)$ is $w\sum_i\zeta^{\rep{i(p+q-s)}}$,
which is $1$ if $p+q=s$ and $0$ otherwise.

(c) The Kronecker product is additive in each factor.

(d) By (a) for $Y$, $P_i(X)=\sum_jQ_{ij}$, so $\mathcal E_X(G)=\sum_{i,j}Q_{ij}\otimes G(i)$; in the
same way $P_j(Y)=\sum_iQ_{ij}$ by (a) for $X$; and
$\sum_{i,j}Q_{ij}=\bigl(\sum_iP_i(X)\bigr)\bigl(\sum_jP_j(Y)\bigr)=I_E$.

(e) By (b), $Q_{ij}Q_{kl}=P_i(X)P_k(X)P_j(Y)P_l(Y)$, and (a) for $X$ and $Y$ gives the first claim.
By (b), $\mathcal E_{XY}(G)=\sum_s\sum_{i+j=s}Q_{ij}\otimes G(s)=\sum_{i,j}Q_{ij}\otimes G(i+j)$.

(f) $(\zeta^{\rep c}I_E)^N=(\zeta^N)^{\rep c}I_E=I_E$. The matrix $X'=\zeta^{\rep c}I_E$ commutes
with $Y$, and $P_i(X')=w\bigl(\sum_t\zeta^{\rep{t(c-i)}}\bigr)I_E$ is $I_E$ for $i=c$ and $0$
otherwise. So (e) for $X'$ and $Y$ gives
$\mathcal E_{X'Y}(G)=\sum_jP_j(Y)\otimes G(j+c)=\mathcal E_Y(s\mapsto G(s+c))$.

(g) By (e) every $Q_{ij}$ is idempotent. Subadditivity over the finite ring $K$ (the standard facts
before \cref{lem:product}) and \cref{lem:kronecker}(d) give
\[
\lS K{\mathcal P_{X,Y}\bigl((i,j)\mapsto H(i,j)^\iota\bigr)}
\le\sum_{(i,j)}\lS K{Q_{ij}\otimes H(i,j)^\iota}=\sum_{(i,j)}d_S(Q_{ij})\,\lS S{H(i,j)}.
\]
Let $S$ be finite. By (e) the $Q_{ij}$ are idempotents with $Q_{ij}Q_{kl}=0$ for
$(i,j)\ne(k,l)$, and by (a) $\sum_{i,j}Q_{ij}=\sum_iP_i(X)\sum_jP_j(Y)=I_E$. Hence $(y_{ij})\mapsto\sum_{i,j}y_{ij}$ is a bijection
from $\prod_{i,j}Q_{ij}(K^E)$ onto $K^E$, with inverse $u\mapsto(Q_{ij}u)$, and
\cref{lem:kronecker} gives $\card S^{\sum_{i,j}d_S(Q_{ij})}=\card{K^E}=\card S^{W_0}$; as
$\card S\ge2$ for the local ring $S$, $\sum_{(i,j)}d_S(Q_{ij})=W_0$.
\end{proof}

\section{The prism cancellation and the pointwise estimate}\label{sec:prism}

This section proves \cref{thm:groups}(c),(d). The argument runs over a finite local base ring $S$;
a general finite commutative ring is reduced to it by the product formula of \cref{lem:product}.
An oriented prism over $K_{3,3}$ (\cref{lem:orientation}) carries matrices over a finite free
$S$-algebra $K$ with a principal root of unity (\cref{prop:prism-matrices}). At each vertex the
spectral calculus of \cref{sec:images} turns the multiplicative relation between these matrices into
a linear identity between pair sums of defects, and over the twelve vertices these identities cancel
up to one copy of $I_E\otimes F(a)$ and one further pair sum of defects (\cref{prop:cancellation}).
Averaging over a family of circulations gives the pointwise bound (\cref{prop:local-abelian}).
Throughout, $N\ge1$, $Z=\Zm N$, and for $t\in Z$ and an element $y$ of a monoid with $y^N=1$ we
write $y^t=y^{\rep t}$, so that $y^{s+t}=y^sy^t$. Principal roots of unity, the sums $\mathcal E_X$ and $\mathcal P_{X,Y}$,
the image ranks $d_S$, the number $W_0=d_S(I_E)$ and the weights $\lambda_{X,Y}$ are those of
\cref{lem:cyclotomic,lem:spectral,lem:kronecker}.

\subsection{The balanced prism}\label{sec:prism-orientation}

Let $\tau,\eta\colon\nset9\to\nset6$ have the values
$(\tau(0),\dots,\tau(8))=(0,1,2,4,5,3,0,1,2)$ and $(\eta(0),\dots,\eta(8))=(3,4,5,0,1,2,5,3,4)$;
the edge $e\in\nset9$ joins $\tau(e)$ to $\eta(e)$, and these nine edges form a complete bipartite
graph $K_{3,3}$ on $\nset6$. The prism over it has the vertex set $\nset{12}$ and the edge set
$\nset{24}$: for $e\in\nset9$ the edge $e$ goes from $\tau(e)$ to $\eta(e)$ and the edge $9+e$ from
$6+\tau(e)$ to $6+\eta(e)$, and for $u\in\nset6$ the edge $18+u$ goes from $u$ to $6+u$. The
\emph{balanced orientation} reverses exactly the edges $e$ with $9\le e<21$. Its incidence matrix
$B\in\Mat_{\nset{12}\times\nset{24}}(\Z)$ has $B(v,e)=1$ if the reoriented edge $e$ ends at $v$,
$B(v,e)=-1$ if it starts at $v$, and $B(v,e)=0$ otherwise. Define
$\mathrm{in}_0,\mathrm{in}_1,\mathrm{out}_0,\mathrm{out}_1\colon\nset{12}\to\nset{24}$ and
$\kappa^-,\kappa'^-,\kappa^+,\kappa'^+\colon\nset{12}\to\nset9$ by the table
\[
\begin{array}{c|cccccccccccc}
v&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
\mathrm{in}_0(v)&3&4&5&0&1&2&9&10&11&14&12&13\\
\mathrm{in}_1(v)&18&19&20&7&8&6&15&16&17&21&22&23\\
\mathrm{out}_0(v)&0&1&2&5&3&4&12&13&14&9&10&11\\
\mathrm{out}_1(v)&6&7&8&21&22&23&18&19&20&16&17&15\\\hline
\kappa^-(v),\kappa'^-(v)&0,6&1,7&0,8&0,2&1,0&2,1&4,3&3,5&5,4&4,6&3,7&3,8\\
\kappa^+(v),\kappa'^+(v)&0,1&1,2&2,0&0,6&0,7&1,8&3,6&3,7&4,8&4,5&3,4&5,3
\end{array}
\]
and let $L_0,\dots,L_8$ be the lists of edges $(0,5,8,3)$, $(1,3,6,4)$, $(2,4,7,5)$,
$(12,10,13,15)$, $(9,12,17,14)$, $(11,14,16,13)$, $(0,21,9,18)$, $(1,22,10,19)$, $(2,23,11,20)$.
For $\kappa\in\nset9$ and $e\in\nset{24}$ let $n_{\kappa e}\in\N$ be the number of occurrences of $e$
in $L_\kappa$. For an additive commutative monoid $A$ and $\omega=(\omega_\kappa)\in A^{\nset9}$ the
\emph{circulation} of $\omega$ is $c(\omega)\colon\nset{24}\to A$,
$c_e(\omega)=\sum_{\kappa}n_{\kappa e}\omega_\kappa$.

\begin{lemma}[The balanced prism]\label{lem:orientation}
\begin{enumerate}[label=(\alph*)]
\item For every $v\in\nset{12}$ and $i\in\{0,1\}$, $B(v,\mathrm{in}_i(v))=1$ and
$B(v,\mathrm{out}_i(v))=-1$, and $B(v,e)=0$ for every other $e\in\nset{24}$. The list
$(\mathrm{in}_0(v),\mathrm{in}_1(v),\mathrm{out}_0(v),\mathrm{out}_1(v))$ followed by the remaining
edges in increasing order is a permutation of $(0,1,\dots,23)$.
\item The maps $(i,v)\mapsto\mathrm{in}_i(v)$ and $(i,v)\mapsto\mathrm{out}_i(v)$ are bijections
$\{0,1\}\times\nset{12}\to\nset{24}$. Hence for every additive commutative monoid $M$ and every
$\Phi\colon\nset{24}\to M$,
\[
\sum_v\bigl(\Phi(\mathrm{in}_0(v))+\Phi(\mathrm{in}_1(v))\bigr)=\sum_e\Phi(e)
=\sum_v\bigl(\Phi(\mathrm{out}_0(v))+\Phi(\mathrm{out}_1(v))\bigr).
\]
\item For all $\kappa$ and $v$,
$n_{\kappa\,\mathrm{in}_0(v)}+n_{\kappa\,\mathrm{in}_1(v)}=n_{\kappa\,\mathrm{out}_0(v)}+n_{\kappa\,\mathrm{out}_1(v)}$.
Hence for every additive commutative monoid $A$, every $\omega\in A^{\nset9}$ and every $v$,
\[
c_{\mathrm{in}_0(v)}(\omega)+c_{\mathrm{in}_1(v)}(\omega)=c_{\mathrm{out}_0(v)}(\omega)+c_{\mathrm{out}_1(v)}(\omega).
\]
\item For every $v$ there are $\kappa,\kappa'\in\nset9$ with
$(n_{\kappa\,\mathrm{in}_0(v)},n_{\kappa\,\mathrm{in}_1(v)})=(1,0)$ and
$(n_{\kappa'\,\mathrm{in}_0(v)},n_{\kappa'\,\mathrm{in}_1(v)})=(0,1)$, and there are such $\kappa,\kappa'$
for the pair $(\mathrm{out}_0(v),\mathrm{out}_1(v))$.
\end{enumerate}
\end{lemma}

\begin{proof}
All assertions except the displayed identities are finite checks. (a) After reversal the edges $0$
to $8$ and $21$ to $23$ keep their direction and the edges $9$ to $20$ run backwards; reading off
heads and tails gives the first four rows of the table, and each of their columns consists of four
distinct edges. (b) Each of the two pairs of rows lists $0,1,\dots,23$ once, and the sums follow by
reindexing $\sum_e\Phi(e)$ along these bijections. (c) Each $L_\kappa$ is a closed directed walk in
the reoriented prism. By (a) the walk enters $v$ only along $\mathrm{in}_0(v)$ or
$\mathrm{in}_1(v)$ and leaves it only along $\mathrm{out}_0(v)$ or $\mathrm{out}_1(v)$, and a closed
walk enters every vertex as often as it leaves it. Multiplying by $\omega_\kappa$ and summing over
$\kappa$ gives the balance of $c(\omega)$. (d) Take $\kappa^-(v),\kappa'^-(v)$ for the incoming
pair and $\kappa^+(v),\kappa'^+(v)$ for the outgoing pair.
\end{proof}

Let $s_0,s_1\colon\nset{12}\to\nset{12}$ have the values
$(s_0(0),\dots,s_0(11))=(3,4,5,2,0,1,10,11,9,6,7,8)$ and
$(s_1(0),\dots,s_1(11))=(5,3,4,9,10,11,0,1,2,7,8,6)$. Then $\mathrm{in}_i(s_i(v))=\mathrm{out}_i(v)$
for $i\in\{0,1\}$ and every $v$: the edge $\mathrm{out}_i(v)$ leaves $v$ and enters $s_i(v)$. We call
these edges the edges of class $i$; every vertex has one incoming and one outgoing edge of each
class. In the drawing below the vertices carry their numbers and
the arrows the numbers of the edges, class $0$ on the left and class $1$ on the right.
\begin{center}
\begin{tikzpicture}[scale=0.62,>=stealth,every node/.style={font=\scriptsize}]
\foreach \nm/\xo/\vl in {b/0/{0,3,2,5,1,4},t/3.4/{6,10,7,11,8,9}}{
  \foreach \vv [count=\ii from 0] in \vl {
    \node[circle,draw,inner sep=0.5pt,minimum size=11pt] (\nm\ii) at ([shift={(\xo,0)}]{90-60*\ii}:1.25) {$\vv$};}}
\foreach \nm/\vl in {b/{0,5,2,4,1,3},t/{12,10,13,11,14,9}}{
  \foreach \ee [count=\ii from 0] in \vl {
    \pgfmathtruncatemacro{\jj}{mod(\ii+1,6)}
    \draw[->] (\nm\ii) -- node[auto,inner sep=1pt]{$\ee$} (\nm\jj);}}
\foreach \nm/\xo/\vl/\el in {p/7.0/{0,5,11,6}/{6,23,15,18},q/10.0/{1,3,9,7}/{7,21,16,19},r/13.0/{2,4,10,8}/{8,22,17,20}}{
  \foreach \vv [count=\ii from 0] in \vl {
    \node[circle,draw,inner sep=0.5pt,minimum size=11pt] (\nm\ii) at ([shift={(\xo,0)}]{135-90*\ii}:1.05) {$\vv$};}
  \foreach \ee [count=\ii from 0] in \el {
    \pgfmathtruncatemacro{\jj}{mod(\ii+1,4)}
    \draw[->] (\nm\ii) -- node[auto,inner sep=1pt]{$\ee$} (\nm\jj);}}
\end{tikzpicture}
\end{center}

\subsection{Matrices on the prism}\label{sec:prism-matrices}

Let $\Gamma$ be a group, $b\in\Z^{\nset{12}}$, $x\colon\nset{24}\to\Gamma$ and $J\in\Gamma$. Following
\cite[Definition~2.5]{LiPrism}, the pair $(x,J)$ is a \emph{group solution} modulo $N$ of the system
$Bx=b$ in $\Gamma$ if $x_e^N=1$ and $x_eJ=Jx_e$ for every $e$, if $x_ex_l=x_lx_e$ whenever
$B(v,e)\ne0$ and $B(v,l)\ne0$ for some $v$, and if
$x_0^{B(v,0)}x_1^{B(v,1)}\cdots x_{23}^{B(v,23)}=J^{b_v}$ for every $v$. The image of a group
solution under a group homomorphism $\Gamma\to\Gamma'$ is a group solution in $\Gamma'$.

\begin{proposition}[Prism matrices]\label{prop:prism-matrices}
Let $K$ be a commutative ring, $N\ge1$ and $\zeta\in K$ with $\zeta^N=1$, and let $b_0=1$ and
$b_v=0$ for $v\in\nset{12}\setminus\{0\}$. There are a finite nonempty set $E$ and matrices
$U_e\in\Mat_{E\times E}(K)$, $e\in\nset{24}$, such that $U_e^N=I_E$ for every $e$ and, for every
$v\in\nset{12}$, $U_{\mathrm{in}_0(v)}$ commutes with $U_{\mathrm{in}_1(v)}$, $U_{\mathrm{out}_0(v)}$
commutes with $U_{\mathrm{out}_1(v)}$, and
\[
U_{\mathrm{in}_0(v)}U_{\mathrm{in}_1(v)}=\bigl(\zeta^{b_v}I_E\bigr)\,U_{\mathrm{out}_0(v)}U_{\mathrm{out}_1(v)},
\]
where $b_v$ is read in $Z$, so that $\zeta^{b_v}=\zeta^{\rep{b_v\bmod N}}$.
\end{proposition}

\begin{proof}
The graph of $\tau,\eta$ is simple and triangle-free, and every vertex has degree at least $3$. The
permutation theorem \cite[Theorem~5.15, p.~18]{LiPrism}, applied with the balanced orientation, the
modulus $N$ and the right-hand side $b$, gives a finite nonempty set $E$ and permutations $X_e$ of
$E\times Z$ such that $(X,J_0)$ is a group solution modulo $N$ of $Bx=b$ in the symmetric group of
$E\times Z$, where $J_0(d,t)=(d,t+1)$. The $X_e$ commute with $J_0$, so $(X,J_0)$ is a group
solution in the centraliser $C$ of $J_0$. The monomial representation
\cite[Definition~6.1, Lemma~6.2 and Proposition~6.3(a), pp.~19--20]{LiPrism} sends $\pi\in C$ to
the matrix whose entry at $(d',d)$ is $\zeta^{\rep j}$ if $\pi(d,0)=(d',j)$ for some $j\in Z$ and
$0$ otherwise; since $\zeta^N=1$ it is a group homomorphism from $C$ to the units of
$\Mat_{E\times E}(K)$ that maps $J_0^n$ to $\zeta^nI_E$ for $n\in\Z$, the exponent read in $Z$. Both
results are declarations of batch \texttt{B0074} of \cite{clarelab2026B0074}. The images $U_e$ of
the $X_e$ therefore form a group solution modulo $N$ with distinguished element $\zeta I_E$, and
$U_e^N=I_E$. At $v$ the entries $B(v,e)$ are nonzero exactly at the four edges of column $v$ of the
table, with the values of \cref{lem:orientation}(a); these four matrices commute pairwise, so the
vertex product may be taken in the order $\mathrm{in}_0,\mathrm{in}_1,\mathrm{out}_0,\mathrm{out}_1$
and reads $U_{\mathrm{in}_0(v)}U_{\mathrm{in}_1(v)}U_{\mathrm{out}_0(v)}^{-1}U_{\mathrm{out}_1(v)}^{-1}=\zeta^{b_v}I_E$.
Multiplying on the right by $U_{\mathrm{out}_1(v)}U_{\mathrm{out}_0(v)}=U_{\mathrm{out}_0(v)}U_{\mathrm{out}_1(v)}$
gives the relation.
\end{proof}

\subsection{One circulation}\label{sec:prism-vertex}

In this subsection $K$ is a commutative ring, $\zeta\in K$ a principal $N$-th root of unity and
$w\in K$ an element with $wN=1$; $E$ is a finite set and $I,J$ are sets. For a map
$H\colon Z\to\Mat_{I\times J}(K)$ we write $\mathcal E_X[H(j)]$ for $\mathcal E_X(H)$, and for a map
$H\colon Z\times Z\to\Mat_{I\times J}(K)$ we write $\mathcal P_{X,Y}[H(i,j)]$ for
$\mathcal P_{X,Y}(H)$; the letters $i,j,s$ inside the brackets are the summation indices in $Z$.

Let $A$ be an additive commutative group, $\psi\colon Z\to A$ an additive map, $H$ a map from $A$
to matrices over $K$, $c\colon\nset{24}\to A$ and $U_e\in\Mat_{E\times E}(K)$ for $e\in\nset{24}$.
The edge $e$ carries the arguments
$z_e(t)=\psi(t)+c_e$, $t\in Z$, and the \emph{value family} $t\mapsto H(z_e(t))$ on the cyclic index
set $Z$. At a vertex $v$ the incoming pair of edges gives the pair of matrices
$U_v^-=(U_{\mathrm{in}_0(v)},U_{\mathrm{in}_1(v)})$ and the pair of arguments
$z_v^-(i,j)=(z_{\mathrm{in}_0(v)}(i),z_{\mathrm{in}_1(v)}(j))\in A\times A$, the outgoing pair gives
$U_v^+$ and $z_v^+$ in the same way, and for $y=(y_1,y_2)\in A\times A$ we write
$\sigma(y)=y_1+y_2$ and $\dfct H(y)=\dfct H(y_1,y_2)$.
Each pair carries two families on $Z\times Z$, the \emph{sum family} $(i,j)\mapsto H(\sigma(z_v^\pm(i,j)))$
and the \emph{defect family} $(i,j)\mapsto\dfct H(z_v^\pm(i,j))$, which is the sum family minus
the two value families. The proof of \cref{prop:cancellation} turns the multiplicative relation at
$v$ into a linear identity between these families. The marginal formulas of \cref{lem:spectral}
write the value families of the two edges of a pair as pair sums. If
$c_{\mathrm{in}_0(v)}+c_{\mathrm{in}_1(v)}=c_{\mathrm{out}_0(v)}+c_{\mathrm{out}_1(v)}$, both sum
families at $v$ are one and the same function of $i+j$; the convolution identity of
\cref{lem:spectral} turns their pair sums into sums over the products of the two matrices, and the
shift identity turns the relation between these products into a translation of the argument by
$b_v$. What remains at $v$ is the alternating sum of the four value families, the two defect
families, and, at the vertex $0$ where $b_0=1$, the translation by $a=\psi(1)$. Over the twelve
vertices the value families cancel, since every edge is incoming at one vertex and outgoing at one
vertex, and the translation at $0$ leaves the constant $H(a)$ and one defect family whose second
argument is $a$.

For the next statement let $S$ be a local commutative ring, $K$ a commutative $S$-algebra with
structure map $\iota$ that is finite as a set and free and finitely generated as an $S$-module, and
let $\zeta,w\in K$ be as above. Let $E$ be a finite set and $U_e\in\Mat_{E\times E}(K)$,
$e\in\nset{24}$, matrices with the properties stated in \cref{prop:prism-matrices} for this $\zeta$,
and let $\lambda_v^\pm=\lambda_{U_v^\pm}$ be the weights of the two pairs at $v$.

\begin{proposition}[Cancellation for one circulation]\label{prop:cancellation}
Let $I,J$ be finite sets, $A$ an additive commutative group, $F\colon A\to\Mat_{I\times J}(S)$ a map,
$\psi\colon Z\to A$ an additive map and $c\colon\nset{24}\to A$ a map with
$c_{\mathrm{in}_0(v)}+c_{\mathrm{in}_1(v)}=c_{\mathrm{out}_0(v)}+c_{\mathrm{out}_1(v)}$ for every $v$.
Put $a=\psi(1)$ and define $z_v^\pm$ and $\sigma$ as above. Then
\begin{multline*}
W_0\,\lS S{F(a)}\le\sum_v\sum_{i,j\in Z}\Bigl(\lambda_v^-(i,j)\,\lS S{\dfct F(z_v^-(i,j))}
+\lambda_v^+(i,j)\,\lS S{\dfct F(z_v^+(i,j))}\Bigr)\\
+\sum_{i,j\in Z}\lambda_0^+(i,j)\,\lS S{\dfct F(\sigma(z_0^+(i,j)),a)}.
\end{multline*}
\end{proposition}

\begin{proof}
Step 1 (one vertex). Let $X_1,X_2,X_3,X_4\in\Mat_{E\times E}(K)$ with $X_l^N=I_E$ for every $l$,
$X_1X_2=X_2X_1$, $X_3X_4=X_4X_3$ and $X_1X_2=(\zeta^bI_E)X_3X_4$ for some $b\in Z$, let
$c_1,c_2,c_3,c_4\in A$ with $c_1+c_2=c_3+c_4$, put $z_l(t)=\psi(t)+c_l$, and let $H$ be a map from
$A$ to $\Mat_{I\times J}(K)$. We show
\begin{multline*}
\mathcal E_{X_1}[H(z_1(j))]+\mathcal E_{X_2}[H(z_2(j))]-\mathcal E_{X_3}[H(z_3(j))]-\mathcal E_{X_4}[H(z_4(j))]\\
=\mathcal P_{X_3,X_4}\bigl[H(z_3(i)+z_4(j)+\psi(b))-H(z_3(i))-H(z_4(j))\bigr]
-\mathcal P_{X_1,X_2}\bigl[\dfct H(z_1(i),z_2(j))\bigr].\tag{$\ast$}
\end{multline*}
By the marginal formulas of \cref{lem:spectral},
$\mathcal E_{X_1}[H(z_1(j))]=\mathcal P_{X_1,X_2}[H(z_1(i))]$ and
$\mathcal E_{X_2}[H(z_2(j))]=\mathcal P_{X_1,X_2}[H(z_2(j))]$, and in the same way for $X_3,X_4$.
The pair sums are additive in the family, so it remains to show
$\mathcal P_{X_1,X_2}[H(z_1(i)+z_2(j))]=\mathcal P_{X_3,X_4}[H(z_3(i)+z_4(j)+\psi(b))]$. Put
$G(s)=H(\psi(s)+c_1+c_2)$ for $s\in Z$. Since $\psi$ is additive, $z_1(i)+z_2(j)=\psi(i+j)+c_1+c_2$,
and the convolution identity of \cref{lem:spectral} for the commuting pair $X_1,X_2$ gives
$\mathcal P_{X_1,X_2}[H(z_1(i)+z_2(j))]=\mathcal E_{X_1X_2}[G(s)]$. As $X_3$ and $X_4$ commute,
$(X_3X_4)^N=I_E$, and the shift identity of \cref{lem:spectral} applied to
$X_1X_2=(\zeta^bI_E)X_3X_4$ gives $\mathcal E_{X_1X_2}[G(s)]=\mathcal E_{X_3X_4}[G(s+b)]$, which is
$\mathcal P_{X_3,X_4}[G(i+j+b)]$ by the convolution identity again. Finally
$G(i+j+b)=H(z_3(i)+z_4(j)+\psi(b))$ because $c_1+c_2=c_3+c_4$.

Step 2 (the vertex $0$). For $u,u'\in A$ one has
$H(u+u'+a)-H(u)-H(u')=\dfct H(u,u')+\dfct H(u+u',a)+H(a)$. The pair sum is additive, and by
\cref{lem:spectral} its value at the constant family $H(a)$ is $I_E\otimes H(a)$.

Step 3 (summation). Applying $\iota$ entrywise preserves differences, so the defect of
$F^\iota\colon x\mapsto F(x)^\iota$ is $(\dfct F)^\iota$. Put $\Phi_e=\mathcal E_{U_e}[F(z_e(j))^\iota]$,
$R_v=\mathcal P_{U_v^-}[\dfct F(z_v^-(i,j))^\iota]$, $T_v=\mathcal P_{U_v^+}[\dfct F(z_v^+(i,j))^\iota]$
and $Y=\mathcal P_{U_0^+}[\dfct F(\sigma(z_0^+(i,j)),a)^\iota]$. At $v$ apply $(\ast)$ to $H=F^\iota$,
the four matrices of $U_v^-$ and $U_v^+$, the image $b$ of $b_v$ in $Z$ and the four values of $c$ at
these edges. For $v\ne0$ one has $b=0$ and $\psi(0)=0$, so the first pair sum is $T_v$; for $v=0$
one has $\psi(b)=a$, and Step~2 turns it into $T_0+Y+I_E\otimes F(a)^\iota$. Hence
\[
\Phi_{\mathrm{in}_0(v)}+\Phi_{\mathrm{in}_1(v)}-\Phi_{\mathrm{out}_0(v)}-\Phi_{\mathrm{out}_1(v)}
=T_v-R_v+\mathbf 1_{v=0}\bigl(Y+I_E\otimes F(a)^\iota\bigr)
\]
for every $v$. By \cref{lem:orientation}(b) the left-hand sides add up to
$\sum_e\Phi_e-\sum_e\Phi_e=0$, so that $I_E\otimes F(a)^\iota=\sum_v(R_v-T_v)-Y$. Since
$I_E^2=I_E$, \cref{lem:kronecker} gives $\lS K{I_E\otimes F(a)^\iota}=W_0\,\lS S{F(a)}$, and the
subadditivity of $\lS K\cdot$ under sums and differences bounds the right-hand side by
$\sum_v(\lS K{R_v}+\lS K{T_v})+\lS KY$. Finally each of these $25$ pair sums is formed with a
commuting pair of matrices whose $N$-th powers are $I_E$, and the image bound of
\cref{lem:spectral} bounds its $\ell_K$ by the sum of the $\ell_S$ of its entries weighted by
$\lambda_v^\pm$, which is the corresponding term of the claim.
\end{proof}

\subsection{Averaging over circulations}\label{sec:prism-average}

\begin{proposition}[The local abelian estimate]\label{prop:local-abelian}
Let $A$ be a finite additive commutative group, $g=\card A$, $S$ a finite local commutative ring and
$I,J$ finite sets.
\begin{enumerate}[label=(\alph*)]
\item Let $K$, $\iota$, $\zeta$, $w$, $E$ and $U_e$ be as in \cref{prop:cancellation}, with $K$
nontrivial and $E$ nonempty, let $\psi\colon Z\to A$ be additive and $F\colon A\to\Mat_{I\times J}(S)$
a map. Then, with $a=\psi(1)$,
\[
g^2\lS S{F(a)}\le24\sum_x\sum_y\lS S{\dfct F(x,y)}+g\sum_x\lS S{\dfct F(x,a)}.
\]
\item If $g$ is a unit in $S$, then for every $F\colon A\to\Mat_{I\times J}(S)$ the inequality of
(a) holds for every $a\in A$, and
\[
g\sum_x\lS S{F(x)}\le25\sum_x\sum_y\lS S{\dfct F(x,y)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Put $T=\sum_x\sum_y\lS S{\dfct F(x,y)}$ and $T_a=\sum_x\lS S{\dfct F(x,a)}$. Let $(e,e')$ be the
incoming or the outgoing pair at a vertex $v$. The map $A^{\nset9}\to A\times A$,
$\omega\mapsto(c_e(\omega),c_{e'}(\omega))$, is a homomorphism, and it is surjective: with $\kappa,\kappa'$
as in \cref{lem:orientation}(d), the element with $x$ at $\kappa$, $y$ at $\kappa'$ and $0$ elsewhere
is mapped to $(x,y)$. Its fibres are the cosets of its kernel and have $g^9/g^2=g^7$ elements each,
so for all $s,t\in A$ and $h\colon A\times A\to\R$
\[
\sum_{\omega\in A^{\nset9}}h\bigl(s+c_e(\omega),t+c_{e'}(\omega)\bigr)=g^7\sum_x\sum_yh(x,y),
\]
since $(x,y)\mapsto(s+x,t+y)$ is a bijection of $A\times A$. For every $\omega$ the circulation
$c(\omega)$ is balanced by \cref{lem:orientation}(c), and \cref{prop:cancellation} applies with
$c=c(\omega)$. Sum the resulting $g^9$ inequalities. The left-hand sides add up to
$g^9W_0\,\lS S{F(a)}$. For the incoming pair at $v$, the display with $s=\psi(i)$, $t=\psi(j)$ and
$h(x,y)=\lS S{\dfct F(x,y)}$, multiplied by $\lambda_v^-(i,j)$ and summed over $i,j$, gives
$(\sum_{i,j}\lambda_v^-(i,j))g^7T$, and in the same way for the outgoing pair. For the extra pair at
$0$ take $h(x,y)=\lS S{\dfct F(x+y,a)}$; since $y\mapsto x+y$ is a bijection of $A$,
$\sum_x\sum_yh(x,y)=gT_a$, and the sum is $(\sum_{i,j}\lambda_0^+(i,j))g^8T_a$. Every weight sum is
at most $W_0$ by \cref{lem:spectral}, and $T,T_a\ge0$. Hence
\[
g^9W_0\,\lS S{F(a)}\le12\cdot2\cdot W_0g^7T+W_0g^8T_a.
\]
By \cref{lem:kronecker}, $W_0>0$, and $g>0$; dividing by $g^7W_0$ gives the claim.

(b) Let $a\in A$ and let $N\ge1$ be a unit in $S$ with $Na=0$, for instance $N=g$. Let
$K=S[X]/(\Phi_N)$ and $\zeta$ the class of $X$. By \cref{lem:cyclotomic}, $\zeta$ is a principal
$N$-th root of unity, $K$ is free and finitely generated over $S$ and finite, it is nontrivial
because the local ring $S$ is nontrivial, and $N$ is a unit in $K$; let $w$ be its inverse.
\Cref{prop:prism-matrices} gives $E$ and $U_e$. Since $Na=0$, the additive map $\Z\to A$,
$t\mapsto ta$, vanishes on $N\Z$ and induces an additive $\psi\colon Z\to A$ with $\psi(1)=a$, and
(a) gives the pointwise inequality at $a$. With $N=g$ it holds at every $a$; summing it over $a$ and
using $\sum_a\sum_x\lS S{\dfct F(x,a)}=T$, with $T$ as in (a), gives $g^2\sum_a\lS S{F(a)}\le25gT$, and we divide by
$g>0$.
\end{proof}

\subsection{Proofs for abelian groups and uniform defects}

\begin{proof}[Proof of \cref{thm:groups}(c)]
Let $a\in G$ and $N\ge1$ a unit in $S$ with $Na=0$. If $S$ is local, the proof of
\cref{prop:local-abelian}(b) gives the pointwise inequality at $a$. In general, \cref{lem:product}
gives a finite set $\Lambda$, finite local commutative rings $S_\lambda$ and a ring isomorphism
$e\colon S\to\prod_\lambda S_\lambda$ with components $e_\lambda$. Each $e_\lambda$ is a ring
homomorphism, so $N$ is a unit in every $S_\lambda$. Put $F_\lambda(x)=F(x)^{e_\lambda}$; since
$e_\lambda$ preserves differences, $\dfct F_\lambda(x,y)=\dfct F(x,y)^{e_\lambda}$, and the product
formula of \cref{lem:product} gives $\lS S{F(x)}=\sum_\lambda\lS{S_\lambda}{F_\lambda(x)}$ and
$\lS S{\dfct F(x,y)}=\sum_\lambda\lS{S_\lambda}{\dfct F_\lambda(x,y)}$. Adding the local pointwise
inequalities at $a$ over $\lambda$ and interchanging the finite sums gives the pointwise inequality
over $S$; this is the form with a unit $N$, and $N=g$ gives it at every $a$ when $g$ is a unit. In
that case the local mean inequalities of \cref{prop:local-abelian}(b) add up in the same way to the
mean inequality over $S$.
\end{proof}

\begin{proof}[Proof of \cref{thm:groups}(d)]
Let $x$ and $N$ be as stated and define $H\colon\Zm N\to\Mat_{I\times J}(S)$ by
$H(j)=F(x^{\rep j})$. Since $x^N=1$, $x^{\rep{i+j}}=x^{\rep i}x^{\rep j}$ for $i,j\in\Zm N$, so
$\dfct H(i,j)=\dfct F(x^{\rep i},x^{\rep j})$ and every defect of $H$ has $\lS S\cdot\le r$. Also
$x^{\rep1}=x$: for $N\ge2$ one has $\rep1=1$, and for $N=1$ one has $x=x^1=1=x^0$. The group $\Zm N$
has $N$ elements and $N$ is a unit in $S$, so the pointwise inequality of \cref{thm:groups}(c) at
the element $1$ gives
\[
N^2\lS S{F(x)}=N^2\lS S{H(1)}\le24\sum_{i,j}\lS S{\dfct H(i,j)}+N\sum_i\lS S{\dfct H(i,1)}
\le24N^2r+N\cdot Nr=25N^2r,
\]
and we divide by $N^2>0$.

The consequence on elements of finite order stated after \cref{thm:groups}, and the consequence on
additive maps under the hypotheses of (b), follow. If $x$ has finite order $\ord(x)>0$ and
$\ord(x)$ is a unit in $S$, take $N=\ord(x)$. If $G$ is finite, $g=\card G$ is a unit in $S$ and
$F(xy)=F(x)+F(y)$ for all $x,y$, then every defect is $0$, so $\lS S{\dfct F(x,y)}=0$, and $N=g$
and $r=0$ give $\lS S{F(x)}\le0$. Hence $\lS S{F(x)}=0$, the finite image of $F(x)$, which contains $0$,
has exactly one element, and $F(x)$ maps every column of the identity matrix of $J$ to $0$; hence $F(x)=0$.
\end{proof}

\section{Selection, fields and the dependence on the group}\label{sec:selection}

This section proves \cref{thm:groups}(a),(b) and \cref{thm:obstruction}. \Cref{lem:transfer}, the
selection argument of batch \texttt{B0033} of \cite{clarelab2026math} written for an arbitrary
subadditive and even real function $\mu$ on an additive commutative group, replaces a map $F$ on a
finite group by a map $B$ with $B(1)=0$ whose defects are uniformly bounded by a multiple of the
mean defect of $F$ and which differs from $F$ little on average. A uniform bound $\mu(B(h))\le Cr$
for such normalised maps thereby becomes a mean bound with coefficient $6C+3$, and $6C+2$ if
$\mu(0)=0$. Over a field in which
$\card G\ne0$, \cref{lem:normalized-field} gives $C=36$ from the rank certificate of
\cite{LiPrism} on the prism over $K_{3,3}$, and $6\cdot36+2=218$. Over a finite commutative ring the
pointwise estimate of \cref{sec:prism}, restricted to cyclic subgroups, gives $C=25$ and the
coefficient $6\cdot25+2=152$ of \cref{thm:groups}(b), proved in \cref{sec:prism-rings}.

For $k$-linear maps $f,f'\colon V\to W$ with $W$ finite-dimensional,
$\rk(f+f')\le\rk(f)+\rk(f')$ and $\rk(-f)=\rk(f)$, since the range of $f+f'$ lies in the sum of the
ranges of $f$ and $f'$ and $-f$ has the range of $f$; the same holds for matrices over $k$ with
finitely many rows and columns.

For a finite group, invertible matrices $T_g$ and a normalised cocycle, the research note
\cite[\S``Mean to uniform defect'']{SauersMLFRS} chooses matrices $S_g$ among the translates with
$S_1=I$, mean rank distance at most $3\varepsilon$ to $T_g$ and all multiplicative defects at most
$6\varepsilon$, where $\varepsilon$ is the mean defect.

\begin{lemma}[Transfer]\label{lem:transfer}
Let $G$ be a finite group, $g=\card G$, $M$ an additive commutative group and $\mu\colon M\to\R$ a
map with $\mu(u+v)\le\mu(u)+\mu(v)$ and $\mu(-u)=\mu(u)$ for all $u,v\in M$. Let
$F\colon G\to M$ be a map and $T=\sum_x\sum_y\mu(\dfct F(x,y))$.
\begin{enumerate}[label=(\alph*)]
\item There is a map $B\colon G\to M$ such that $B(1)=0$,
\[
g^2\mu(\dfct B(s,h))\le6T\quad\text{for all }s,h\in G,\qquad\text{and}\qquad
g\sum_h\mu(B(h)-F(h))\le3T.
\]
\item Let $C\in\R$ be such that for every map $B\colon G\to M$ and every $r\in\R$ with $B(1)=0$
and $\mu(\dfct B(s,h))\le r$ for all $s,h\in G$ one has $\mu(B(h))\le Cr$ for all $h\in G$. Then
\[
g\sum_h\mu(F(h))\le(6C+3)\,T.
\]
\item If $\mu(0)=0$, there is a map $B$ as in \textup{(a)} with $g\sum_h\mu(B(h)-F(h))\le2T$, and
under the hypothesis of \textup{(b)}, $g\sum_h\mu(F(h))\le(6C+2)\,T$.
\end{enumerate}
\end{lemma}

\begin{proof}
Subadditivity and evenness give $\mu(u-v)\le\mu(u)+\mu(v)$. For $h,x\in G$ put $L_h(x)=F(hx)-F(x)$; then
$L_h(xy)-L_h(x)=\dfct F(hx,y)-\dfct F(x,y)$. Substituting $u=xy$ and using that $x\mapsto hx$ is a
bijection of $G$,
\[
\sum_x\sum_u\mu(L_h(u)-L_h(x))=\sum_x\sum_y\mu(L_h(xy)-L_h(x))\le2T\qquad(h\in G).
\]
For every $h$ choose $x_h$ minimising $x\mapsto\sum_u\mu(L_h(u)-L_h(x))$, and put $B(h)=L_h(x_h)$
and $E_h(u)=L_h(u)-B(h)$. Then $B(1)=0$, and comparing the minimum with the mean over $x$,
\[
g\sum_u\mu(E_h(u))\le2T\quad\text{for every }h,\qquad\text{hence}\qquad
\sum_h\sum_u\mu(E_h(u))\le2T.
\]
For $s,h,x\in G$ one has $\dfct B(s,h)=-E_{sh}(x)+E_s(hx)+E_h(x)$, since the terms $L$ cancel.
Summing $\mu$ of the right-hand side over $x$, with $u=hx$ in the middle term, gives
$g\,\mu(\dfct B(s,h))\le\sum_x\mu(E_{sh}(x))+\sum_u\mu(E_s(u))+\sum_x\mu(E_h(x))$, and multiplying by
$g$ and applying the first bound three times gives $g^2\mu(\dfct B(s,h))\le6T$. Finally
$B(h)-F(h)=-E_h(x)+\dfct F(h,x)$ for every $x$, so summing over $h$ and $x$ gives
$g\sum_h\mu(B(h)-F(h))\le2T+T$. This proves (a).

(b) For the map $B$ of (a) and $r=6T/g^2$ the hypothesis gives $\mu(B(h))\le Cr$, and
$\mu(F(h))\le\mu(B(h))+\mu(B(h)-F(h))$; summing over $h$ and multiplying by $g$ gives
$g\sum_h\mu(F(h))\le g^2Cr+3T=(6C+3)\,T$.

(c) Now $\mu\ge0$, since $0=\mu(u-u)\le\mu(u)+\mu(-u)=2\mu(u)$. Let
$\Psi_h(z)=\sum_u\mu(L_h(u)-z)$ and choose $B(h)$ among the $L_h(x)$ and $F(h)$ with least
$\Psi_h$, taking $B(1)=L_1(x)=0$ at $h=1$, where $\Psi_1(0)=0$. The bound $g\Psi_h(B(h))\le2T$ and
hence the bound on $\dfct B$ hold as in (a). Since $L_h(u)-F(h)=\dfct F(h,u)$, also
$\Psi_h(B(h))\le\Psi_h(F(h))=\sum_u\mu(\dfct F(h,u))$, and summing
$\mu(B(h)-F(h))\le\mu(L_h(x)-B(h))+\mu(\dfct F(h,x))$ over $h$ and $x$ gives
$g\sum_h\mu(B(h)-F(h))\le\sum_h\Psi_h(B(h))+T\le2T$. The second claim follows as in (b).
\end{proof}

By the facts on ranks above, $\mu=\rk$ satisfies the hypotheses of \cref{lem:transfer} on
$M=\Hom_k(V,W)$ for every $k$-vector space $V$ and finite-dimensional $W$. For a finite group $G$,
$g=\card G$, a map $F\colon G\to\Hom_k(V,W)$ and $T=\sum_x\sum_y\rk(\dfct F(x,y))$, \cref{lem:transfer}(a) therefore
gives $B\colon G\to\Hom_k(V,W)$ with $B(1)=0$, $\rk(\dfct B(s,h))\le\fl{6T/(g\cdot g)}$ for all
$s,h\in G$, the floor being taken in $\N$ because the rank is a natural number, and
$g\sum_h\rk(B(h)-F(h))\le3T$.

The uniform bound over a field uses the prism over $K_{3,3}$ in its standard orientation. Let
$\tau=(0,1,2,4,5,3,0,1,2)$ and $\eta=(3,4,5,0,1,2,5,3,4)$; the nine pairs $(\tau_e,\eta_e)$ are the
edges of $K_{3,3}$ on $\{0,1,2\}\cup\{3,4,5\}$. The standard prism has the vertex set $\nset{12}$
and the $24$ edges $e\in\nset{24}$ with tail and head $(\tau_e,\eta_e)$ for $e<9$,
$(\tau_{e-9}+6,\eta_{e-9}+6)$ for $9\le e<18$ and $(e-18,e-12)$ for $18\le e<24$. No edge is a loop,
every vertex is the head of an edge (of one of the edges $0,\dots,5$ or $18,\dots,23$), and
$\sum_v(\deg v-1)=36$.

\begin{lemma}[Normalised field estimate]\label{lem:normalized-field}
Let $G$ be a finite group, $k$ a field in which $\card G\ne0$, $a,b\in\N$,
$B\colon G\to\Mat_{\nset a\times\nset b}(k)$ a map with $B(1)=0$ and $r\in\R$ with
$\rk(\dfct B(s,t))\le r$ for all $s,t\in G$. Then $\rk(B(h))\le36r$ for every $h\in G$.
\end{lemma}

\begin{proof}
Let $h\in G$ and $N=\ord(h)$. Then $N$ divides $\card G$, so $N\ne0$ in $k$; let $K$ be the $N$-th
cyclotomic field over $k$, $\iota\colon k\to K$ its structure map and $\zeta\in K$ a primitive
$N$-th root of unity. For a matrix $P$ over $k$ one has $\rk(P^\iota)=\rk(P)$: there are $L,R$ over
$k$ with $LPR=I_{\rk(P)}$, and $P=UU'$ with $U$ having $\rk(P)$ columns. Since
$0\le\rk(\dfct B(1,1))\le r$, the largest natural number $n_0\le r$ exists. Define
$H\colon\Zm N\to\Mat_{\nset a\times\nset b}(K)$ by $H(j)=B(h^{\rep j})^\iota$. As $h^N=1$,
$h^{\rep{i+j}}=h^{\rep i}h^{\rep j}$, so $\dfct H(i,j)=\dfct B(h^{\rep i},h^{\rep j})^\iota$ has rank
at most $n_0$; moreover $H(0)=0$ and $H(1)=B(h)^\iota$ (for $N=1$ because $h=1$).

Put $\beta_v=1$ for $v=0$ and $\beta_v=0$ for the other vertices. By
\cite[Theorem~5.15, p.~18]{LiPrism}, applied to $K_{3,3}$, the standard orientation, $\beta$ and $N$,
there are a finite nonempty set $E$ and permutations $x_e$ $(e\in\nset{24})$ of $E\times\Zm N$
commuting with the shift $J(d,j)=(d,j+1)$, with $x_e^N=1$, with $x_ex_f=x_fx_e$ whenever $e$ and $f$
have a common vertex, and with signed product $J^{\beta_v}$ of the $x_e$ at every vertex $v$. The
monomial representation \cite[Definition~6.1, Lemma~6.2 and Proposition~6.3(a), pp.~19--20]{LiPrism}
maps the centraliser of $J$ homomorphically to the invertible matrices in $\Mat_{E\times E}(K)$ and
$J^c$ to $\zeta^cI_E$. The images $X_e$ of the $x_e$ therefore satisfy $X_e^N=I_E$, commute whenever
their edges have a common vertex, and have the vertex products $\zeta^{\beta_v}I_E$. These are the
hypotheses of the rank certificate \cite[Theorem~7.8]{LiPrism} for $K$, $\zeta$, $H$, the standard
prism and the $X_e$, which gives
\[
\rk\Bigl(\sum_vH(\beta_v)\Bigr)\le n_0\sum_v(\deg v-1)=36n_0.
\]
Here $\sum_vH(\beta_v)=H(1)+11\,H(0)=B(h)^\iota$, so $\rk(B(h))=\rk(B(h)^\iota)\le36n_0\le36r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:groups}(a)]
Let $g=\card G$, fix bases of $V$ and $W$, and let $M(x)$ be the matrix of $F(x)$. Then
$\rk(F(x))=\rk(M(x))$ and $\rk(\dfct F(x,y))=\rk(\dfct M(x,y))$. By the facts on ranks, $\mu=\rk$
satisfies the hypotheses of \cref{lem:transfer} on the matrices of this size, and by
\cref{lem:normalized-field} the hypothesis of \cref{lem:transfer}(b) with $C=36$. As $\rk(0)=0$,
\cref{lem:transfer}(c) gives
$g\sum_x\rk(M(x))\le(6\cdot36+2)\sum_x\sum_y\rk(\dfct M(x,y))$ in $\R$, and both sides are natural
numbers.
\end{proof}

For an arbitrary space $V$ a uniform bound for the normalised maps comes from maps on $\Z$, through
the powers of one element of $G$.

\begin{corollary}\label{cor:coefficient}
Let $G$ be a finite group, $g=\card G$, $k$ a field in which $g\ne0$, $V$ a $k$-vector space, $W$ a
finite-dimensional $k$-vector space and $F\colon G\to\Hom_k(V,W)$ a map. Let $K\in\N$ be such that
for every $r\in\N$ and every map $f\colon\Z\to\Hom_k(V,W)$ with $\rank(\dfct f(a,b))\le r$ for all
$a,b\in\Z$ one has $\rank(f(j)-jf(1))\le Kr$ for all $j\in\Z$. Then
\[
g\sum_x\rk(F(x))\le(6K+3)\sum_x\sum_y\rk(\dfct F(x,y)).
\]
\end{corollary}

\begin{proof}
Let $T=\sum_x\sum_y\rk(\dfct F(x,y))$ and let $B$ be the map of the selection above, so that
$\rk(\dfct B(x,y))\le s$ for all $x,y\in G$ with $s=\fl{6T/(g\cdot g)}$, and
$g\sum_h\rk(B(h)-F(h))\le3T$. We show $\rk(B(h))\le Ks$ for every $h\in G$. Then
$\rk(F(h))\le\rk(B(h))+\rk(B(h)-F(h))$, summed over $h$ and multiplied by $g$, gives
$g\sum_h\rk(F(h))\le g^2Ks+3T\le(6K+3)\,T$, since $g^2s\le6T$. Let $h\in G$ and put
$\varphi(j)=B(h^j)$ on $\Z$. Then $\dfct\varphi(a,b)=\dfct B(h^a,h^b)$, so
$\rank(\dfct\varphi(a,b))\le s$, and the hypothesis at $j=\ord(h)$ gives
$\rank(-jB(h))=\rank(\varphi(j)-j\varphi(1))\le Ks$, as $\varphi(j)=B(1)=0$. Since
$\ord(h)$ divides $g$, the image of $j$ in $k$ is nonzero, so $-jB(h)$ has the range of $B(h)$ and
$\rk(B(h))\le Ks$.
\end{proof}

\subsection{Dependence on the group}\label{sec:prism-rings}

Over a finite local commutative ring the pointwise estimate restricts to cyclic subgroups. Let $G$ be
a group, $S$ a finite local commutative ring, $I,J$ finite sets, $F\colon G\to\Mat_{I\times J}(S)$ a
map and $r\in\R$ with $\lS S{\dfct F(x,y)}\le r$ for all $x,y\in G$. Then $\lS S{F(x)}\le25r$ for
every $x\in G$ and every natural number $N>0$ such that $x^N=1$ and $N$ is a unit in $S$. Indeed
$H(j)=F(x^{\rep j})$ on $\Zm N$ has the defects $\dfct H(i,j)=\dfct F(x^{\rep i},x^{\rep j})$, since
$x^N=1$, and $H(1)=F(x)$; the pointwise inequality of \cref{prop:local-abelian} for the group
$\Zm N$ of order $N$ at the element $1$ gives $N^2\lS S{F(x)}\le24N^2r+N\cdot Nr=25N^2r$.

\begin{proof}[Proof of \cref{thm:groups}(b)]
First let $S$ be local. The function $\mu=\lS S\cdot$ on $\Mat_{I\times J}(S)$ is subadditive and
even by the standard facts before \cref{lem:product}. For $B\colon G\to\Mat_{I\times J}(S)$ with
$B(1)=0$ and $\lS S{\dfct B(s,h)}\le r$ for all $s,h$, and for $h\in G$, one has $h^g=1$ and $g$ is
a unit in $S$, so the cyclic restriction with $N=g$ gives $\lS S{B(h)}\le25r$. Hence
\cref{lem:transfer}(c) with $C=25$, applicable as $\lS S0=0$, gives
$g\sum_x\lS S{F(x)}\le152\sum_x\sum_y\lS S{\dfct F(x,y)}$. For general $S$, \cref{lem:product}
gives a ring isomorphism $e\colon S\to\prod_\lambda S_\lambda$ onto a finite product of finite local
rings; $g$ is a unit in every $S_\lambda$, the maps $F_\lambda(x)=F(x)^{e_\lambda}$ have the defects
$\dfct F(x,y)^{e_\lambda}$, and the local inequalities for the $F_\lambda$ add up to the inequality
over $S$ by the two identities of \cref{lem:product}.
\end{proof}

For every field $k$ and every matrix $T$ over $k$ with finitely many columns,
$\lS kT=\rk(T)\log\card k$, since the range of $v\mapsto Tv$ is a $k$-vector space of dimension
$\rk(T)$, and $\log\card k>0$ if $k$ is finite. Over a finite field $k$ an integer is a unit exactly
when it is nonzero in $k$, so \cref{thm:groups}(b), the two inequalities of
\cref{thm:groups}(c) when $g\ne0$ in $k$, \cref{thm:groups}(d) and \cref{thm:obstruction} for
$S=k$, with $153$ in place of $152$ in (b), with $r\log\card k$ in place of $r$ in (d) and divided by $\log\card k$, are the rank forms
stated after \cref{thm:groups}.

When $\card{\ab G}$ is not a unit, an additive map defeats every coefficient.

\begin{lemma}[A scalar additive map]\label{lem:scalar-failure}
Let $G$ be a finite group and $S$ a finite commutative ring such that $\card{\ab G}$ is not a unit in
$S$. There is a map $F\colon G\to\Mat_{\nset1\times\nset1}(S)$ with $F(xy)=F(x)+F(y)$ for all
$x,y\in G$ and $\lS S{F(x)}>0$ for some $x\in G$.
\end{lemma}

\begin{proof}
Write $H=\ab G$ additively and $n=\card H\ge1$. A product of units is a unit, so some prime $p$
dividing $n$ is not a unit in $S$. Then $ps=0$ for some $s\ne0$ in $S$: otherwise multiplication by
$p$ on the finite set $S$ is injective, hence surjective, and $p$ is a unit. By Cauchy's theorem $H$
has an element of order $p$, so multiplication by $p$ on $H$ is not injective, hence not surjective,
and some $z\in H$ lies outside $pH$. On the $\Zm p$-vector space $H/pH$ there is a linear functional
$f$ with value $1$ at the class of $z$, and $1\mapsto s$ defines an additive map $\Zm p\to S$ since
$ps=0$. Let the entry of $F(x)$ be the image of $x$ under the composite of $G\to H\to H/pH$, $f$
and this map; it is additive in $x$. For a preimage $x$ of $z$ the entry of $F(x)$ is $s$, so the
image of $F(x)$ contains $0$ and $s\ne0$, and $\lS S{F(x)}>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:obstruction}]
Let $F$ be the map of \cref{lem:scalar-failure}. All its defects are $0$, and $\lS S0=0$, so the
left-hand side is $0$ for every $C\in\R$; the terms $\lS S{F(x)}$ are nonnegative, one of them is
positive, and $g>0$, so the right-hand side is positive. The map is chosen before $C$. For an abelian
group $A$, written additively, apply this to $A$ written multiplicatively: it is commutative, so its
abelianisation is isomorphic to it and has order $\card A$, and the map, read on $A$, satisfies
$F(x+y)=F(x)+F(y)$.
\end{proof}

For a fixed group whose abelianisation has unit order a constant exists.

\begin{lemma}[Unit abelianisation]\label{lem:unit-abelianization}
Let $G$ be a finite group, $g=\card G$, $S$ a finite commutative ring in which $\card{\ab G}$ is a
unit, $I,J$ finite sets and $F\colon G\to\Mat_{I\times J}(S)$ a map. Then
$\lS S{F(x)}\le\sum_a\sum_b\lS S{\dfct F(a,b)}$ for every $x\in G$, and
\[
g\sum_x\lS S{F(x)}\le g^2\sum_x\sum_y\lS S{\dfct F(x,y)}.
\]
\end{lemma}

\begin{proof}
Let $U\subseteq S^I$ be the sum of the images $\dfct F(a,b)(S^J)$ over all $a,b\in G$; it is the
image of the matrix whose columns are those of all the $\dfct F(a,b)$, so
$\log\card U\le\sum_a\sum_b\lS S{\dfct F(a,b)}$. Let $\pi\colon S^I\to S^I/U$ be the quotient map.
Then $x\mapsto\pi\circ F(x)$ is a homomorphism from $G$ to the additive group of $S$-linear maps
$S^J\to S^I/U$, since $\pi\circ\dfct F(x,y)=0$. It factors through $\ab G$, so
$\card{\ab G}\,\pi\circ F(x)=0$, and as $\card{\ab G}$ is a unit, $\pi\circ F(x)=0$. Hence
$F(x)(S^J)\subseteq U$, which gives the first inequality; summing over $x$ and multiplying by $g$
gives the second.
\end{proof}

\section{Arithmetic transfer, height and the cyclic examples}\label{sec:arithmetic}

\subsection{Integer lattices and the Smith formula}\label{sec:lattices}

For an integer matrix $T$ we compare the image size $\Nq{p^k}T$ modulo a prime power with the bound
$p^{k\rQ T}$ given by the rational rank; the defect is measured by the exponent of $p$ in the
determinantal divisor $\dv T$ (\cref{sec:defs}). When a Smith basis of the image of $T$ is given,
all three invariants are read off from its coefficients (parts (a) to (c) below); the two
inequalities of part (d) and the facts on minors of part (e) hold for every $T$. The divisor is
bounded by the height in \cref{sec:height}, and parts (d) and (e) are the local inputs of
\cref{sec:primewise}. Throughout, $I$ and $J$ are finite sets.

\begin{proposition}[Smith normal form]\label{prop:smith}
Let $T\in\MatZ IJ$. Let first $r\in\N$, $(b_i)_{i\in\iota}$ a basis of the $\Z$-module $\Z^I$ indexed
by a set $\iota$, $\varphi\colon\nset r\to\iota$ an injective map and $a_0,\dots,a_{r-1}\in\Z$ such
that $(a_lb_{\varphi(l)})_{l\in\nset r}$ is a basis of the subgroup $\{Tv:v\in\Z^J\}$ of $\Z^I$. Then
\begin{enumerate}[label=(\alph*)]
\item $r=\rQ T$;
\item $\dv T=\prod_{l\in\nset r}\abs{a_l}$;
\item for every prime $p$ and every $k\in\N$,
$\Lq{p^k}T=\sum_{l\in\nset r}\max\bigl(0,\ k-\vp p{a_l}\bigr)\log p$.
\end{enumerate}
Without this assumption:
\begin{enumerate}[label=(\alph*),resume]
\item for every prime $p$ and every $k\in\N$,
\[
\Lq{p^k}T\le k\,\rQ T\log p\qquad\text{and}\qquad
k\,\rQ T\log p-\Lq{p^k}T\le\vp p{\dv T}\log p;
\]
\item for every $s\in\N$, $\dvs sT\ge0$ and $\dvs sT$ divides $\det\sub Tef$ for all injective maps
$e\colon\nset s\to I$ and $f\colon\nset s\to J$; there are injective maps $e\colon\nset{\rQ T}\to I$
and $f\colon\nset{\rQ T}\to J$ with $\det\sub Tef\ne0$; and $\dv T\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) to (c). Every $a_l$ is nonzero, since a basis contains no zero element. Let
$B\in\Mat_{I\times\nset r}(\Z)$ have the columns $b_{\varphi(l)}$, let
$\Lambda\in\Mat_{\nset r\times I}(\Z)$ have as row $l$ the coordinate function of the basis $(b_i)$
at $\varphi(l)$, and let $A$ be the diagonal matrix with entries $a_l$; then $\Lambda B=I_r$, since
$\varphi$ is injective. Let $C\in\Mat_{\nset r\times J}(\Z)$ have as column $j$ the coordinates of
the column $j$ of $T$ in the basis $(a_lb_{\varphi(l)})$, so that $T=BAC$; for every $l$ choose
$w_l\in\Z^J$ with $Tw_l=a_lb_{\varphi(l)}$, and let $R$ have the columns $w_l$. Then $CR=I_r$:
indeed $BACR=TR=BA$, and $BA$ is injective, its columns forming a basis of the image of $T$.

(a) Over $\Q$, $T$ factors through $\Q^r$, so $\rQ T\le r$, and $\Lambda TR=A$ has rank $r$, so
$r\le\rQ T$.

(b) For injective maps $e\colon\nset r\to I$ and $f\colon\nset r\to J$ the matrices $B[e,\cdot]$,
$A$ and $C[\cdot,f]$ are square of size $r$, and
$\det\sub Tef=\det B[e,\cdot]\,\bigl(\prod_la_l\bigr)\det C[\cdot,f]$. Hence $\prod_la_l$ divides
$\dv T=\dvs rT$ by (a), and $\dv T=s\prod_la_l$ with $s\in\Z$. Let $p$ be a prime. Reduced modulo
$p$, $B$ has the left inverse $\Lambda$ and $C$ the right inverse $R$, so both have rank $r$ over
$\Zm p$, and there are injective $e,f$ with $p\nmid\det B[e,\cdot]$ and $p\nmid\det C[\cdot,f]$.
Since $\dv T$ divides $\det\sub Tef$ and $\prod_la_l\ne0$, $s$ divides
$\det B[e,\cdot]\det C[\cdot,f]$, and $p\nmid s$. Hence $\abs s=1$, and since a greatest common
divisor is nonnegative, $\dv T=\prod_l\abs{a_l}$.

(c) Put $q=p^k$. Modulo $q$, $B$ has the left inverse $\Lambda$, so $v\mapsto Bv$ is injective and
$\Nq qT$ is the size of the image of $AC$; $C$ has the right inverse $R$, so $C$ maps $(\Zm q)^J$ onto
$(\Zm q)^r$, and the image of $AC$ is that of $A$, the product of the sets $a_l(\Zm q)$. Writing
$v=\vp p{a_l}$, multiplication by $a_l$ has kernel of size $p^{\min(k,v)}$ on $\Zm{p^k}$, hence image
of size $p^{k-\min(k,v)}$, and $k-\min(k,v)=\max(0,k-v)$. Taking logarithms gives (c).

(d) and (e). The first assertion of (e) holds because a greatest common divisor is nonnegative and
divides each of the integers of which it is the greatest common divisor. By the Smith normal form
theorem of Mathlib (\texttt{Submodule.smithNormalForm}), applied to the standard basis of $\Z^I$ and
the subgroup $\{Tv:v\in\Z^J\}$, data as in the first part exist for every $T$, and $r=\rQ T$ by (a).
Every $a_l$ is nonzero, so $\dv T=\prod_l\abs{a_l}\ge1$ by (b), and for a prime $p$ the injective
maps $e,f$ chosen in the proof of (b) satisfy
$\det\sub Tef=\det B[e,\cdot]\,\bigl(\prod_la_l\bigr)\det C[\cdot,f]\ne0$. Let $p$ be a prime,
$k\in\N$ and $v_l=\vp p{a_l}$. By (c), $\Lq{p^k}T=\sum_l\max(0,k-v_l)\log p\le kr\log p$ and
$kr\log p-\Lq{p^k}T=\sum_l\min(k,v_l)\log p\le\sum_lv_l\log p$, and
$\sum_lv_l=\vp p{\prod_l\abs{a_l}}=\vp p{\dv T}$ by (b).
\end{proof}

The kernel size modulo an arbitrary $q\ge1$ in terms of the elementary divisors is given in
\cite[Lemma~2.1, equation~(9)]{KamiyaTakemuraTerao2008}.

\subsection{Divisor and height}\label{sec:height}

Here the determinantal divisor of an integer matrix is bounded by its height
(\cref{lem:minor-height}), and the height of $A-B-C$ by the heights of $A$, $B$ and $C$
(\cref{lem:three-terms}); in \cref{sec:primewise} the two estimates are applied to the defects
$D(x,y)=F(xy)-F(x)-F(y)$. Throughout, $I$ and $J$ are finite sets, and for a real square matrix $X$
indexed by a finite set $K$ we put $\mathcal J(X)=\det(I_K+X)$.

We use the following standard facts on real matrices. A positive semidefinite matrix $X$ is
orthogonally diagonalisable with nonnegative eigenvalues $\lambda_i$, so that
$\mathcal J(X)=\prod_i(1+\lambda_i)$ is at least $1$ and at least $\det X=\prod_i\lambda_i$, and
$X=ZZ^t$ for a real square matrix $Z$. For every real matrix $Z$ the matrices $Z^tZ$ and $ZZ^t$ are
positive semidefinite, and so is $Z^tQZ$ for positive semidefinite $Q$; a positive definite matrix
$P$ has $\det P>0$ and a positive definite inverse. We use Sylvester's determinant identity
$\det(I_K+ZY)=\det(I_L+YZ)$ for rectangular matrices of compatible sizes. Factoring out an
invertible $P$ gives $\det(P+ZZ^t)=\det P\,\det(I_L+Z^tP^{-1}Z)$.

Two consequences are used below. If $P$ is positive definite and $R=ZZ^t$ is positive
semidefinite, then $\det(P+R)=\det P\,\det(I+Z^tP^{-1}Z)\ge\det P$, since $Z^tP^{-1}Z$ is positive
semidefinite. Applied to $P=I+Y$, this gives $\mathcal J(Y)\le\mathcal J(Y+R)$ for positive
semidefinite $Y$ and $R$.

\begin{lemma}[Minor estimate]\label{lem:minor-height}
For every $T\in\MatZ IJ$, $\log\dv T\le\hgt T$.
\end{lemma}

\begin{proof}
Put $r=\rQ T$ and $d=\dv T$. By \cref{prop:smith}(e) there are injective maps
$e\colon\nset r\to I$ and $f\colon\nset r\to J$ with $\det\sub Tef\ne0$, and $1\le d$ divides
$\det\sub Tef$, so $1\le d\le\abs{\det\sub Tef}$. The determinant commutes with the cast
$\Z\to\R$; we write $T$ also for $T_\R$. Let $U$ be the $I\times\nset r$ matrix of the columns
$f(b)$ of $T$ and $M=\sub Tef$ the matrix of the rows $e(a)$ of $U$. Splitting the sum over the rows
of $U$ into those in the range of $e$ and the others gives $U^tU=M^tM+U_1^tU_1$, and splitting the
sum over the columns of $T$ gives $TT^t=UU^t+T_1T_1^t$, where $U_1$ and $T_1$ consist of the
remaining rows of $U$ and the remaining columns of $T$. By the facts above and Sylvester's identity,
\[
(\det M)^2=\det(M^tM)\le\mathcal J(M^tM)\le\mathcal J(U^tU)=\mathcal J(UU^t)\le\mathcal J(TT^t)
=\det(I_J+T^tT).
\]
Hence $d^2\le\det(I_J+T^tT)$, and taking logarithms gives $\log d\le\hgt T$.
\end{proof}

\begin{lemma}[Three terms]\label{lem:three-terms}
For $A,B,C\in\MatZ IJ$, $\hgt{A-B-C}\le3\hgt A+3\hgt B+3\hgt C$.
\end{lemma}

\begin{proof}
Casting to $\R$ is additive, so it suffices to show, for real $A,B,C$,
\[
\det\bigl(I_J+(A-B-C)^t(A-B-C)\bigr)\le\det(I_J+A^tA)^3\det(I_J+B^tB)^3\det(I_J+C^tC)^3,
\]
and then to take logarithms, all four factors being at least $1$, and divide by $2$. We need two
inequalities for positive semidefinite $S,R,X$. First, $\mathcal J(S+R)\le\mathcal J(S)\mathcal
J(R)$: write $R=ZZ^t$ and $P=I+S$; then $\mathcal J(S+R)=\det P\,\det(I+Z^tP^{-1}Z)$ and
$\mathcal J(R)=\mathcal J(Z^tZ)$, and $Z^tZ=Z^tP^{-1}Z+Z^t(I-P^{-1})Z$, where
$I-P^{-1}=P^{-1}(S+S^tS)P^{-1}$ is positive semidefinite, so the monotonicity of $\mathcal J$ gives
$\det(I+Z^tP^{-1}Z)\le\mathcal J(Z^tZ)$. Second, $\mathcal J(X+X+X)\le\mathcal J(X)^3$: the matrix
$3X^tX+X^tXX$ is positive semidefinite and $(I+X)^3=I+3X+(3X^tX+X^tXX)$, so
$\mathcal J(3X)\le\det((I+X)^3)=\mathcal J(X)^3$.

Write $\Gamma(X)=XX^t$. Expanding the products, in which the mixed terms cancel, gives
\[
3\Gamma(A)+3\Gamma(B)+3\Gamma(C)=\Gamma(A-B-C)+\Gamma(A+B)+\Gamma(A+C)+\Gamma(B-C).
\]
The monotonicity of $\mathcal J$, then the first inequality twice and the second three times, give
\[
\mathcal J(\Gamma(A-B-C))\le\mathcal J\bigl(3\Gamma(A)+3\Gamma(B)+3\Gamma(C)\bigr)
\le\mathcal J(\Gamma(A))^3\,\mathcal J(\Gamma(B))^3\,\mathcal J(\Gamma(C))^3,
\]
all factors being at least $1$. By Sylvester's identity $\mathcal J(XX^t)=\det(I_J+X^tX)$ for each
$X$, which is the claim.
\end{proof}

\subsection{The arithmetic theorem}\label{sec:primewise}

This subsection proves \cref{thm:integral}. Throughout, $G$ is a finite group, $g=\card G$, $I$ and
$J$ are finite sets, and $F\colon G\to\MatZ IJ$ is a map with defect $D(x,y)=F(xy)-F(x)-F(y)$.
The rational mean-rank inequality with coefficient $c>0$ is
\begin{equation}\label{eq:rank-hypothesis}
g\sum_x\rQ{F(x)}\le c\sum_x\sum_y\rQ{D(x,y)}.
\end{equation}

For $T\in\MatZ IJ$, a prime $p$ and $e\in\N$ put $\delta_{p,e}(T)=e\,\rQ T\log p-\Lq{p^e}T$. If
$a_0,\dots,a_{r-1}$ are Smith coefficients of $T$ as in \cref{prop:smith}, then $r=\rQ T$,
$\dv T=\prod_l\abs{a_l}$,
\[
\delta_{p,e}(T)=\sum_l\min\bigl(e,\vp p{a_l}\bigr)\log p\qquad\text{and}\qquad
\vp p{\dv T}=\sum_l\vp p{a_l}:
\]
a coefficient $a_l$ with $\vp p{a_l}=v$ is seen modulo $p^e$ at $\max(0,e-v)$ of the $e$ levels.
Hence $0\le\delta_{p,e}(T)\le\vp p{\dv T}\log p$ for every $e$ (\cref{prop:smith}(d)), so the
valuation of the divisor bounds the levels hidden modulo every power of $p$ at once. In
\cref{thm:integral}(a) the loss at $p$ is paid by the levels that the defects hide modulo $p^e$.

The coefficients $153$ and $25$ in \cref{thm:integral} come from the estimates of
\cref{thm:groups} over the rings $\Zm q$, to which they apply since $\Lq qT=\lS{\Zm q}{T\bmod q}$
for $q\ge1$. A natural number $n$ is a unit in $\Zm q$ if and only if $\gcd(q,n)=1$.

\begin{corollary}\label{cor:residues}
Let $G$ be a finite group, $g=\card G$ and $q\ge1$ a natural number.
\begin{enumerate}[label=(\alph*)]
\item If $\gcd(q,g)=1$, then for all finite sets $I,J$ and every map $F\colon G\to\MatZ IJ$ with
defect $D$,
\[
g\sum_x\Lq q{F(x)}\le153\sum_x\sum_y\Lq q{D(x,y)}.
\]
If moreover $G$ is commutative, then
\[
g^2\Lq q{F(a)}\le24\sum_x\sum_y\Lq q{D(x,y)}+g\sum_x\Lq q{D(x,a)}\qquad\text{for every }a\in G,
\]
and $g\sum_x\Lq q{F(x)}\le25\sum_x\sum_y\Lq q{D(x,y)}$.
\item If $\gcd(q,\card{\ab G})>1$, there is a map $F\colon G\to\MatZ{\nset1}{\nset1}$ with defect
$D$ such that $D(x,y)\bmod q=0$ for all $x,y\in G$ and
\[
C\sum_x\sum_y\Lq q{D(x,y)}<g\sum_x\Lq q{F(x)}\qquad\text{for every }C\in\R.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Reduction modulo $q$ is a ring homomorphism, so $x\mapsto F(x)\bmod q$ has the defect
$(x,y)\mapsto D(x,y)\bmod q$. (a) Since $g$ is a unit in $\Zm q$, \cref{thm:groups}(b) over $\Zm q$
gives the first inequality with $152$, hence with $153$, as $\Lq qT\ge0$. If $G$ is commutative, \cref{thm:groups}(c) for the additive group with
the underlying set of $G$ and $x+y=xy$ gives the other two. (b) The integer $\card{\ab G}$ is not a
unit in $\Zm q$. By \cref{lem:scalar-failure} there are a map
$F_0\colon G\to\Mat_{\nset1\times\nset1}(\Zm q)$ with $F_0(xy)=F_0(x)+F_0(y)$ and $x_0\in G$ with $\lS{\Zm q}{F_0(x_0)}>0$. Let
$F(x)$ have as entry the least nonnegative representative of the entry of $F_0(x)$. Then
$D(x,y)\bmod q=0$, so the left-hand side is $0$ for every $C$, while by the standard facts before
\cref{lem:product} the right-hand side is at least $g\,\lS{\Zm q}{F_0(x_0)}>0$.
\end{proof}

For a prime $p$ and $e\ge1$, $\gcd(p^e,n)=1$ if and only if $p\nmid n$. Hence
\cref{cor:residues}(a) applies to $q=p^e$ for every $e\in\N$ when $p\nmid g$, and
\cref{cor:residues}(b) to $q=p^e$ with $e\ge1$ when $p\mid\card{\ab G}$.

\begin{proof}[Proof of \cref{thm:integral}]
We first prove the rank inequalities. By \cref{prop:smith}(e), $\dv{F(x)}\ge1$ for every $x$; choose a prime
$l>g+\sum_x\dv{F(x)}$. Then $l$ divides neither $g$ nor any $\dv{F(x)}$, and \cref{prop:smith}(d)
with $p=l$ and $e=1$ gives $\Lq l{F(x)}=\rQ{F(x)}\log l$ and $\Lq l{D(x,y)}\le\rQ{D(x,y)}\log l$.
By \cref{cor:residues}(a) with $q=l$,
\[
g\log l\sum_x\rQ{F(x)}=g\sum_x\Lq l{F(x)}\le153\sum_x\sum_y\Lq l{D(x,y)}
\le153\log l\sum_x\sum_y\rQ{D(x,y)},
\]
and dividing by $\log l>0$ gives the inequality with $153$. For commutative $G$ the pointwise
inequality and the inequality with $25$ of \cref{cor:residues}(a) give the other two in the same
way, the coefficients $24$ and $g$ being nonnegative.

Let now $c>0$ satisfy \eqref{eq:rank-hypothesis}, let $p$ be a prime and $e\in\N$.

(a) By \cref{prop:smith}(d), $\Lq{p^e}{F(x)}\le e\,\rQ{F(x)}\log p$ for every $x$. Multiplying
\eqref{eq:rank-hypothesis} by $e\log p/(c\,g^2)\ge0$ gives
\[
\frac{\sum_x\Lq{p^e}{F(x)}}{c\,g}\le\frac{e\log p\sum_x\rQ{F(x)}}{c\,g}
\le\frac{e\log p\sum_x\sum_y\rQ{D(x,y)}}{g^2},
\]
so the second argument of the maximum in $\Bc pce$ is at most
$\sum_x\sum_y\delta_{p,e}(D(x,y))/g^2$. This sum is nonnegative, hence
\[
\Bc pce\le\frac{\sum_x\sum_y\delta_{p,e}(D(x,y))}{g^2}
\le\frac{\bigl(\sum_x\sum_y\vp p{\dv{D(x,y)}}\bigr)\log p}{g^2}.
\]

(b) Summing the middle bound of (a) with $e=k(p)$ over $p\in S$ and bounding every
$\delta_{p,k(p)}$ as in (a), it suffices to show $\sum_{p\in S}\vp pa\log p\le\log a$ for
$a=\dv T$, $T\in\MatZ IJ$. By \cref{prop:smith}(e), $a\ge1$, and the factorisation of $a$ gives
$\log a=\sum_{p\mid a}\vp pa\log p$, a sum of nonnegative terms that contains every term with
$p\in S$ and $\vp pa>0$.

(c) By \cref{lem:minor-height,lem:three-terms},
$\log\dv{D(x,y)}\le\hgt{D(x,y)}\le3\hgt{F(xy)}+3\hgt{F(x)}+3\hgt{F(y)}$. For fixed $x$ the map
$y\mapsto xy$ is a bijection of $G$, so summing over $x$ and $y$ gives
$\sum_x\sum_y\log\dv{D(x,y)}\le9g\sum_x\hgt{F(x)}$; divide by $g^2$.

(d) Let $c_0=153$, or $c_0=25$ if $G$ is commutative and $c'<153$, so that $c_0\le c'$, and let
$p\nmid g$. Then $\gcd(p^e,g)=1$, and \cref{cor:residues}(a) with $q=p^e$ gives
$g\sum_x\Lq q{F(x)}\le c_0\sum_x\sum_y\Lq q{D(x,y)}$. Every $\Lq qT$ is nonnegative, so
$\sum_x\Lq q{F(x)}/(c'g)\le\sum_x\sum_y\Lq q{D(x,y)}/g^2$, and $\Bc p{c'}e=0$.

It remains to check the stated coefficients. For $x\in G$ let $f_x\colon\Q^J\to\Q^I$ be $v\mapsto F(x)_\Q v$; the
defect of $x\mapsto f_x$ at $(x,y)$ is $v\mapsto D(x,y)_\Q v$, and the ranks of these maps are the rational ranks. Since $\Q$ has
characteristic zero, \cref{thm:groups}(a) for $x\mapsto f_x$ gives \eqref{eq:rank-hypothesis} with $218$,
hence with $120009$, the ranks being nonnegative. The rank inequalities proved first give it with
$153$, and with $25$ for commutative $G$.
\end{proof}

Let $c>0$ satisfy \eqref{eq:rank-hypothesis}. If a prime $p$ divides none of the integers
$\dv{D(x,y)}$, then by \cref{thm:integral}(a) $\Bc pce=0$, that is,
$\sum_x\Lq{p^e}{F(x)}/g\le c\sum_x\sum_y\Lq{p^e}{D(x,y)}/g^2$ for every $e\in\N$.
For every finite set $S$ of primes, every $k\colon\N\to\N$ and every real $t>0$, the number of
$p\in S$ with $t\le\Bc pc{k(p)}$ is at most
$9\sum_x\hgt{F(x)}/(g\,t)$, by \cref{thm:integral}(b),(c) and the nonnegativity of the losses.

For every map $F$ a larger coefficient gives a proportionally smaller loss: for all real $c_0,c$
with $0<c_0\le c$ and all $p,e\in\N$,
\[
\Bc pce\le\frac{c_0}c\,\Bc p{c_0}e\le\Bc p{c_0}e,
\]
since with $a=\sum_x\Lq{p^e}{F(x)}/g$ and $b=\sum_x\sum_y\Lq{p^e}{D(x,y)}/g^2\ge0$ one has
$a/c-b=(c_0/c)(a/c_0-b)-(1-c_0/c)\,b$.

Conversely, the rational mean-rank inequality is necessary for \cref{thm:integral}(a): if $c>0$ and
$\Bc pce\le\bigl(\sum_x\sum_y\vp p{\dv{D(x,y)}}\bigr)\log p/g^2$ for every prime $p$ and every
$e\in\N$, then \eqref{eq:rank-hypothesis} holds.
Indeed, by \cref{prop:smith}(d), $\Lq{p^e}T/(e\log p)$ tends to $\rQ T$ as $e\to\infty$ for every
$T$; dividing the hypothesis by $e\log p$ and letting $e\to\infty$ gives
$\max\bigl(0,\sum_x\rQ{F(x)}/(c\,g)-\sum_x\sum_y\rQ{D(x,y)}/g^2\bigr)\le0$.

The coefficient $9$ in \cref{thm:integral}(c) cannot be replaced by a number below $3$: if $K\in\R$
is such that $\sum_x\sum_y\log\dv{D(x,y)}/g^2\le K\sum_x\hgt{F(x)}/g$ for every finite group $G$ and
every map $F\colon G\to\MatZ{\nset1}{\nset1}$ with defect $D$, then $K\ge3$.
For $M\ge1$ let $F(1)=M$ and $F(x)=0$ for $x\ne1$. Then $D(x,y)=\pm M$ on the $3g-2$ pairs with
$x=1$, $y=1$ or $xy=1$, a nonzero $1\times1$ matrix has $\dv T=\abs T$, and
$\sum_x\hgt{F(x)}=\tfrac12\log(1+M^2)$. So $(3g-2)\log M/g^2\le K\log(1+M^2)/(2g)$; letting $M$ tend
to infinity gives $K\ge(3g-2)/g$, and letting $g$ tend to infinity gives $K\ge3$.

Under the rational mean-rank inequality the corrections at all moduli are controlled by the
local losses: the supremum over all $q\ge1$ of the excess $\Phi(q)$ of the uncorrected inequality
modulo $q$ is the sum over
the primes of the largest local losses, and it is attained.

\begin{proposition}\label{prop:all-moduli}
Let $G$ be a finite group, $g=\card G$, $I,J$ finite sets, $F\colon G\to\MatZ IJ$ a map with defect
$D$ and $c>0$ a real number with $g\sum_x\rQ{F(x)}\le c\sum_x\sum_y\rQ{D(x,y)}$. For $q\in\N$ put
\[
\Phi(q)=\frac{\sum_x\Lq q{F(x)}}{c\,g}-\frac{\sum_x\sum_y\Lq q{D(x,y)}}{g^2}.
\]
There are a finite set $P$ of primes and a map $k\colon\N\to\N$ such that, with
$q_0=\prod_{p\in P}p^{k(p)}$,
\begin{enumerate}[label=(\alph*)]
\item $\Bc pce=0$ for every prime $p\notin P$ and every $e\in\N$;
\item $\Bc pce\le\Bc pc{k(p)}$ for every prime $p$ and every $e\in\N$;
\item $\Phi(q_0)=\sum_{p\in P}\Bc pc{k(p)}$;
\item $\Phi(q)\le\Phi(q_0)$ for every $q\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Pi$ be the product of all $\dv{F(x)}$ and all $\dv{D(x,y)}$, so $\Pi\ge1$ by
\cref{prop:smith}(e), let $P$ be the set of primes dividing $\Pi$, and put
$\theta=\sum_x\rQ{F(x)}/(c\,g)-\sum_x\sum_y\rQ{D(x,y)}/g^2\le0$. Since $\Lq1T=0$, $\Phi(1)=0$. Let
$p$ be a prime and $V=\vp p\Pi$. For every $T$ among the $F(x)$ and $D(x,y)$, Smith coefficients
$a_l$ of $T$ as in \cref{prop:smith} exist and satisfy $\vp p{a_l}\le\vp p{\dv T}\le V$, so by
\cref{prop:smith}(c),
$\Lq{p^e}T=\Lq{p^V}T+(e-V)\rQ T\log p$ for $e\ge V$, and
$\Phi(p^e)=\Phi(p^V)+(e-V)\theta\log p\le\Phi(p^V)$. Hence $e\mapsto\Phi(p^e)$ attains its maximum at
some $k(p)\le V$, this maximum is at least $\Phi(1)=0$, and $\Bc pce=\max(0,\Phi(p^e))$ gives (b)
and $\Bc pc{k(p)}=\Phi(p^{k(p)})$. For $p\notin P$, $V=0$, so $\Phi(p^e)\le\Phi(1)=0$, which is (a).
By the Chinese remainder theorem $\Nq{q_1q_2}T=\Nq{q_1}T\,\Nq{q_2}T$ for coprime $q_1,q_2\ge1$, so
$\Phi(q_1q_2)=\Phi(q_1)+\Phi(q_2)$. This gives (c), and for $q\ge1$ it gives
$\Phi(q)=\sum_{p\mid q}\Phi(p^{\vp pq})\le\sum_{p\mid q}\Bc pc{\vp pq}\le\sum_{p\in P}\Bc pc{k(p)}$
by (a) and (b), which is (d).
\end{proof}

Modulo a prime $p$ the logarithm of the image size is a rank over the field $\Zm p$:
$\Lq pT=\rk(T\bmod p)\log p$ for every $T\in\MatZ IJ$, since the image is a vector space over
$\Zm p$ of dimension $\rk(T\bmod p)$. Hence, for every real $C$, the inequality
$g\sum_x\rk(F(x)\bmod p)\le C\sum_x\sum_y\rk(D(x,y)\bmod p)$ implies
$\sum_x\Lq p{F(x)}/g\le C\sum_x\sum_y\Lq p{D(x,y)}/g^2$, a bound without correction for $e=1$.

\subsection{The cyclic family}\label{sec:cyclic}

This subsection proves \cref{thm:cyclic}. Let $m\ge1$ and $n$ be natural numbers, $F(x)=\rep x\,I_n$
the cyclic family on $\Zm m$ of \cref{sec:defs}, $D$ its defect and $S$ the set of primes dividing
$m$; the losses are formed with $g=m$.

\begin{proof}[Proof of \cref{thm:cyclic}]
(a) For $x,y\in\Zm m$ one has $\rep{x+y}\equiv\rep x+\rep y\pmod m$ and $0\le\rep x+\rep y<2m$.
Hence $\rep{x+y}-\rep x-\rep y$ is $-m$ if $m\le\rep x+\rep y$, a \emph{carry pair}, and $0$
otherwise, so $D(x,y)=-mI_n$ on the carry pairs and $D(x,y)=0$ on the others. Since $x\mapsto\rep x$
is a bijection onto $\{0,\dots,m-1\}$ and for $a<m$ exactly $a$ values $b<m$ satisfy $m\le a+b$,
there are $\sum_{a=0}^{m-1}a=m(m-1)/2$ carry pairs. On a carry pair the defect $-mI_n$ has rational
rank $n$, and $\dv{-mI_n}=m^n$: every minor of size $n$ of $-mI_n$ is $(-m)^n$ times a minor of
$I_n$, and the full minor is $(-m)^n$. On the other pairs the rational rank is $0$ and
$\dv0=\dvs00=1$, the empty minor. Summing over the pairs gives the two equalities of the theorem.
For the height, $F(x)_\R^tF(x)_\R=\rep x^2I_n$, so
$\hgt{F(x)}=\tfrac n2\log(1+\rep x^2)\le n\log m$, since $1+\rep x^2\le(\rep x+1)^2\le m^2$.

For the lower bound let $p\in S$, $e=\vp pm$ and $q=p^e$. Every entry of every defect is $0$ or
$-m$, hence divisible by $q$, so $D(x,y)\bmod q=0$ and $\Lq q{D(x,y)}=0$. If $p\nmid\rep x$, then
$\rep x$ is a unit modulo $q$, the image of $F(x)\bmod q$ is $(\Zm q)^n$ and
$\Lq q{F(x)}=ne\log p$. Since $p\mid m$, reduction modulo $p$ is defined on $\Zm m$, so the map
$x\mapsto x+1$ sends the elements $x$ with $p\mid\rep x$ injectively to elements with
$p\nmid\rep x$; hence at least $m/2$ elements satisfy $p\nmid\rep x$. Every $\Lq qT$ is
nonnegative, so
\[
\Bc p{120009}{\vp pm}\ge\frac{\sum_x\Lq q{F(x)}}{120009\,m}\ge\frac{ne\log p}{240018}.
\]
Summing over $p\in S$ and using $\log m=\sum_{p\in S}\vp pm\log p$ gives the lower bound
$n\log m/240018$.

(b) Suppose that $C_0$ has the property. Choose $j\in\N$ with $j\log2>240018\,\abs{C_0}$ and apply
the property to $m=2^{j+1}$, $n=1$, the cyclic family, $S=\{2\}$ and
the constant map $k$ with value $j+1=\vp2m$. By (a) the
left-hand side is at least $(j+1)\log2/240018$, and the mean rational rank of the defects is
$(m-1)/(2m)\in[0,1]$. Hence $(j+1)\log2/240018\le C_0(m-1)/(2m)\le\abs{C_0}<j\log2/240018$, a
contradiction.
\end{proof}

The local losses of the cyclic family are explicit at every prime power dividing $m$: for every real
$c>0$, every prime $p$ and every $e\in\N$ with $p^e\mid m$,
\[
\Bc pce=\frac{n\log p}c\Bigl(e-\frac{1-p^{-e}}{p-1}\Bigr).
\]
Indeed, all defects vanish modulo $p^e$ as in the proof of (a). For $a\in\N$ the image of
$aI_n\bmod p^e$ has $p^{n(e-\min(e,v))}$ elements, where $v$ is the largest exponent with
$p^v\mid a$, or $v=e$ if $a=0$. Since $p^e\mid m$, exactly $m/p^j$ elements $x$ satisfy
$p^j\mid\rep x$ for $j\le e$, so the mean of $\min(e,v)$ over $x$ is
$\sum_{j=1}^ep^{-j}=(1-p^{-e})/(p-1)$, and the maximum in $\Bc pce$ is attained by its second
argument.

The upper bound $n\log m$ for the mean height in (a) is asymptotically exact: for $n\ge1$,
$\sum_x\hgt{F(x)}/(m\,n\log m)$ tends to $1$ as $m$ tends to infinity.
Indeed, $1+a^2\ge(a+1)^2/2$ gives $\hgt{aI_n}\ge n\log(a+1)-\tfrac n2\log2$, and
$\sum_{a<m}\log(a+1)=\log m!\ge m\log m-m$, so
$\sum_x\hgt{F(x)}\ge n\,m\,(\log m-1-\tfrac12\log2)$.

\section{Integer stability}\label{sec:reduction}

This section proves \cref{cor:lower-four} and treats maps on $\Z$ and $\Z^d$. Its ranks are the cardinal ranks of \cref{sec:defs};
a natural number in an inequality of cardinals stands for its image in the cardinals, and for
matrices over a field the rank is the natural number $\rk$.

\subsection{Integer corollaries}\label{sec:intro-consequences}

\begin{proof}[Proof of \cref{cor:lower-four}]
(a) Let $s\ge1$ and identify $C_{2s+1}$ with $\{0,1,\dots,2s\}$ under addition modulo $2s+1$. Put
$\kappa(a)=a$ for $a\le s$ and $\kappa(a)=a-(2s+1)$ for $s<a\le2s$, and $F(a)=\kappa(a)\,\mathrm{id}_\Q$.
Then $\rk(F(a))$ is $0$ for $a=0$ and $1$ otherwise, so $\sum_a\rk(F(a))=2s$. The defect is
$\dfct F(a,b)=\gamma(a,b)\,\mathrm{id}_\Q$ with
$\gamma(a,b)=\kappa(a+b\bmod(2s+1))-\kappa(a)-\kappa(b)$, of rank $1$ if
$\gamma(a,b)\ne0$ and $0$ otherwise. If $a,b\le s$ and $a+b\le s$, or if $a\le s<b$ or
$b\le s<a$, or if $a,b>s$ and $a+b\ge3s+2$, then $\gamma(a,b)=0$: in each case $\kappa(a)+\kappa(b)$
lies in $\{-s,\dots,s\}$ and is congruent to $a+b$ modulo $2s+1$. If $a,b\le s<a+b$, then
$\gamma(a,b)=-(2s+1)$, and if $a,b>s$ with $a+b<3s+2$, then $\gamma(a,b)=2s+1$. For fixed $a\le s$
there are $a$ such $b$, and for fixed $a=s+1+i$ with $i<s$ there are $s-i$ such $b$; so the number
$X$ of pairs with nonzero defect is exactly $\sum_{a=0}^sa+\sum_{i=0}^{s-1}(s-i)=s(s+1)$. The
hypothesis gives $(2s+1)\cdot2s\le KX$. If $K<0$ this contradicts $s\ge1$. If $K\ge0$, then
$2s(2s+1)\le Ks(s+1)$, that is $K\ge4-2/(s+1)$, for every $s\ge1$, and hence $K\ge4$.

(b) Let $s\ge1$, choose a prime $p>2s+1$ and let $F(a)$ be the $1\times1$ matrix with entry
$\kappa(a)\bmod p$. A nonzero element of the field $\Zm p$ has image $\Zm p$, so $\ell(F(a))=\log p$
for $a\ne0$, as $0<\abs{\kappa(a)}\le s<p$. The entry of $\dfct F(a,b)$ is $\gamma(a,b)\bmod p$, and
$\gamma(a,b)\in\{0,\pm(2s+1)\}$ with $2s+1<p$, so $\ell(\dfct F(a,b))=\log p$ on the $s(s+1)$ pairs
of (a) and $0$ elsewhere. Dividing the hypothesis by $\log p>0$ gives $(2s+1)\cdot2s\le Ks(s+1)$,
and $K\ge4$ follows as in (a).

(c) For the map of (b), $\ell(F(1))=\log p$, and by (a) $\dfct F(x,1)\ne0$ only for $x=s$, the only
$x$ with $x\le s<x+1$. The hypothesis gives $m^2\le Ks(s+1)+m$, and $s(s+1)=(m^2-1)/4$, so
$K\ge4(m^2-m)/(m^2-1)=4m/(m+1)$.

(d) For $n\in\N$ choose a prime $p>n+1$, put $F(0)=1$, $F(x)=0$ for $x\ne0$, and $a=0$. Then
$\dfct F(x,0)=-F(0)$ for every $x$, so $\sum_x\ell(\dfct F(x,0))=(n+1)\log p=\ell(F(0))\,(n+1)$, and
$\dfct F(x,y)\ne0$ only if $x=0$, $y=0$ or $x+y=0$, which holds for $3n+1$ pairs, each with
$\ell(\dfct F(x,y))\le\log p$. The claimed inequality therefore holds as soon as
$\max(K,0)(3n+1)<(1-c)(n+1)^2$, which is the case for large $n$ since $c<1$.
\end{proof}

The following example gives a linear lower bound even when the approximating slope may be chosen
freely.

\begin{corollary}\label{cor:free-slope}
For every $r\in\N$ there is a map $f\colon\Z\to\Mat_{\nset{3r}\times\nset{3r}}(\Q)$ with
$\rk(\dfct f(a,c))\le r$ for all $a,c\in\Z$ such that for every
$A\in\Mat_{\nset{3r}\times\nset{3r}}(\Q)$ there is $j\in\Z$ with $2r\le\rk(f(j)-jA)$, and there is
$A\in\Mat_{\nset{3r}\times\nset{3r}}(\Q)$ with $\rk(f(j)-jA)\le2r$ for every $j\in\Z$.
\end{corollary}

The map of the proof is \cite[Example~1.10]{DESTV2024}, with $\alpha_x=1$ if $5\mid x$ and $\alpha_x=0$ otherwise, repeated
$r$ times on the diagonal; the same repeated diagonal example gives
\cite[Proposition~8.11, p.~28]{LiPrism}, with the prescribed slope $f(1)$.

\begin{proof}
For $x\in\Z$ put $\varphi_0(x)=\fl{(2x+2)/5}$, $\varphi_1(x)=\fl{(x+2)/5}$, with the floor in $\Z$,
and $\varphi_2(x)=1$ if $5\mid x$ and $0$ otherwise. Let $f(x)$ be the diagonal matrix of size $3r$
whose entries are $\varphi_0(x),\varphi_1(x),\varphi_2(x)$, each repeated $r$ times. Writing
$x=5a+u$ with $0\le u<5$ one has $\varphi_0(x)=2a+(0,0,1,1,2)_u$ and $\varphi_1(x)=a+(0,0,0,1,1)_u$.
Let $x,y\in\Z$ have residues $u,v$ modulo $5$. If one of $u$, $v$ and the residue of $x+y$ is $0$,
the defects of $\varphi_0$ and $\varphi_1$ at $(x,y)$ vanish; otherwise the defect of $\varphi_2$
vanishes, and inspection of the twelve pairs $(u,v)\in\{1,2,3,4\}^2$ with $5\nmid u+v$ shows that
the defect of $\varphi_0$ or that of $\varphi_1$ vanishes. So at most one of the three diagonal
blocks of the defect is nonzero, and $\rk(\dfct f(x,y))\le r$.

Let $A$ be a matrix, $A'$ its leading $2r\times2r$ block, and for $t\in\Q$ let
$P(t)=\mathrm{diag}(2tI_r,tI_r)-(5t+1)A'$. Then $\det P(t)$ is a polynomial in $t$ whose value at
$t=-1/5$ is $\det\mathrm{diag}(-\tfrac25I_r,-\tfrac15I_r)\ne0$, so it has finitely many roots and
$\det P(t)\ne0$ for some $t\in\N$. For $j=5t+1$ the diagonal blocks of $f(j)$ are $2tI_r,tI_r,0$,
so $P(t)$ is the leading $2r\times2r$ block of $f(j)-jA$, and $\rk(f(j)-jA)\ge\rk(P(t))=2r$.

Let $A_0$ be the diagonal matrix with blocks $\tfrac25I_r,\tfrac15I_r,0$. Then $f(j)-jA_0$ is
diagonal with blocks $(\varphi_0(j)-\tfrac25j)I_r$, $(\varphi_1(j)-\tfrac15j)I_r$ and
$\varphi_2(j)I_r$. If $5\mid j$, the first block is $0$; otherwise the third is $0$. In both cases
$\rk(f(j)-jA_0)\le2r$.
\end{proof}

For free abelian groups of finite rank the bound $76r$ on $\Z$ of \cref{sec:intro-earlier}, which
holds over every field, gives a bound linear in the number of generators. Let $k$ be a field, $L$ and $M$
vector spaces over $k$, $r,d\in\N$ with $d\ge1$, $e_0,\dots,e_{d-1}$ the unit vectors of $\Z^d$, and
$f\colon\Z^d\to\Hom_k(L,M)$ a map with $\rank(\dfct f(x,y))\le r$ for all $x,y\in\Z^d$. Then
$\rank\bigl(f(x)-\sum_{i<d}x_if(e_i)\bigr)\le(76d+d-1)\,r$ for every $x\in\Z^d$.
Indeed, $f(x)-\sum_ix_if(e_i)$ is the sum of $f(\sum_ix_ie_i)-\sum_if(x_ie_i)$, of rank at most
$(d-1)r$ by induction on the number of summands, and of the $d$ maps $f(x_ie_i)-x_if(e_i)$, each of
rank at most $76r$ by \cite[Theorem~1.4]{LiPrism} for $t\mapsto f(te_i)$, whose defects are defects
of $f$.

For the additive map $x\mapsto\sum_ix_if(e_i)$ the rank grows with $d$ already for $r=1$. Let
$d\in\N$, let $E_{ii}$ be the matrix units of $\Mat_{\nset d\times\nset d}(\Q)$, and let
$f\colon\Z^d\to\Mat_{\nset d\times\nset d}(\Q)$ be given by $f(0)=0$ and $f(x)=x_iE_{ii}$ for $x\ne0$,
where $i$ is the least index with $x_i\ne0$. Then $\rk(\dfct f(x,y))\le1$ for all $x,y\in\Z^d$, and
$\rk\bigl(f(1,\dots,1)-\sum_if(e_i)\bigr)=\max(d-1,0)$.
Indeed, $f(z)$ is diagonal with entry $\epsilon_u(z)$ at $u$, where $\epsilon_u(z)=z_u$ if $z_j=0$
for all $j<u$ and $\epsilon_u(z)=0$ otherwise. Let the entry of $\dfct f(x,y)$ at $l$ be nonzero.
Then $x$ and $y$ do not both vanish below $l$. If one of them does, the other agrees with $x+y$
below $l$; if neither does, $\epsilon_l(x)=\epsilon_l(y)=0$, so $\epsilon_l(x+y)\ne0$ and $x+y$
vanishes below $l$. In both cases $\epsilon_u(x+y)=\epsilon_u(x)+\epsilon_u(y)$ for $u<l$, so
$\dfct f(x,y)$ has at most one nonzero entry. Moreover $f(1,\dots,1)=E_{00}$ and
$\sum_if(e_i)=I_d$.

Conversely, a mean bound on cyclic groups for complex matrices gives a bound on $\Z$ with prescribed
slope.

\begin{corollary}\label{cor:reverse}
Let $C\ge0$ be a real number such that for every $N\ge1$, every $n\in\N$ and every map
$P\colon\Zm N\to\Mn n$,
\[
N\sum_x\rk(P(x))\le C\sum_x\sum_y\rk\bigl(P(x+y)-P(x)-P(y)\bigr).
\]
Let $k$ be a field of characteristic zero, $L$ and $M$ vector spaces over $k$, $r\in\N$ and
$f\colon\Z\to\Hom_k(L,M)$ a map with $\rank(\dfct f(a,b))\le r$ for all $a,b\in\Z$. Then for every
$j\in\Z$ the rank of $f(j)-jf(1)$ is a natural number $n$ with $n\le(5C/2+1)\,r$.
\end{corollary}

The proof normalises $f$, compresses a value to an invertible matrix and periodises it on
$\Zm N$. For maps on $\Z$ over a field $k$, \cite[Lemmas~8.1, 8.2 and 8.4 and Proposition~8.7,
pp.~25--26]{LiPrism} state the normalisation, a matrix model $g\colon\N\to\Mat_{\nset n\times\nset n}(k)$
with $g(1)=0$, $g(N)$ invertible and defects of rank at most $r$ for arguments up to $N$, its
periodisation on $\Zm N$ with defects of rank at most $2r$ when $N\ne0$ in $k$, and the dimension
bound $n\le73r$ when moreover $N\ge2$.

\begin{proof}
Put $h(a)=f(a)-af(1)$. By \cref{lem:odd-index}(a), $\dfct h=\dfct f$, and $h(1)=0$. By
\cref{lem:odd-index}(b),(c), $\rank(h(j))\le\rank(h(\abs j))+2r\le(\abs j+3)r$, so $\rank(h(j))$ is a
natural number $n$. The hypothesis for $N=1$, $n=1$ and $P(0)=1$ gives $1\le C$. If $j=0$, then
$n\le r$ by \cref{lem:odd-index}(b); if $j=1$, then $n=0$; if $j=-1$, then
$n\le\rank(h(1))+2r=2r$. In these cases $n\le2r\le(5C/2+1)r$.

Let now $N=\abs j\ge2$. By \cref{lem:compression} there is $u\colon\Z\to\Mn n$ with $u(1)=0$, $u(j)$
invertible and $\rk(\dfct u(a,b))\le r$ for all $a,b\in\Z$. For $x\in\Zm N$ let $\tilde x\in\Z$ be
the representative with $-N/2<\tilde x\le N/2$, that is $\tilde x=\rep x$ if $\rep x\le\fl{N/2}$ and
$\tilde x=\rep x-N$ otherwise, and define $P\colon\Zm N\to\Mn n$ by
$P(x)=u(\tilde x)-\tilde x\,j^{-1}u(j)$. For $x,y\in\Zm N$,
\[
P(x+y)-P(x)-P(y)=\dfct u(\tilde x,\tilde y)
-\Bigl(u(\tilde x+\tilde y)-u(\widetilde{x+y})-(\tilde x+\tilde y-\widetilde{x+y})\,j^{-1}u(j)\Bigr).
\]
The difference $\tilde x+\tilde y-\widetilde{x+y}$ is $0$, $N$ or $-N$. If it is $0$, the bracket is
$0$ and the defect has rank at most $r$. Otherwise the pair $(x,y)$ wraps, and
$\{\tilde x+\tilde y,\widetilde{x+y}\}=\{c,c+N\}$ for some $c\in\Z$; the bracket is then
$\pm\dfct u(c,N)$ if $j=N$ and, as $Nj^{-1}u(j)=-u(-N)$, $\pm\dfct u(c+N,-N)$ if $j=-N$, so the
defect of $P$ has rank at most $2r$. If $\rep x=a$, the pair wraps for exactly
$\min(a,N-a)$ values of $y$, and $4\sum_{a=0}^{N-1}\min(a,N-a)\le N^2$. Hence
\[
\sum_x\sum_y\rk\bigl(P(x+y)-P(x)-P(y)\bigr)\le N^2r+\tfrac14N^2r=\tfrac54N^2r.
\]

Since $N\ge2$, $\tilde1=1$ and $P(1)=-j^{-1}u(j)$, which is invertible, so $\rk(P(1))=n$. From
$P(1)=(P(x+1)-P(x))-(P(x+1)-P(x)-P(1))$ we get $n\le\rk(P(x+1))+\rk(P(x))+r$ for every $x$ except
$x=\fl{N/2}$, the only $x$ for which $(x,1)$ wraps, where the last term is $2r$. For $x=0$ moreover
$n=\rk(P(1))\le\rk(P(1))+\rk(P(0))$. Summing over $x$ and using that $x\mapsto x+1$ is a bijection,
$Nn\le2\sum_x\rk(P(x))+Nr$. By the hypothesis on $C$ and the bound above,
$N\sum_x\rk(P(x))\le\tfrac54CN^2r$. Hence $N^2n\le\tfrac52CN^2r+N^2r$, and $n\le(5C/2+1)r$.
\end{proof}

In the same way a uniform answer to \cite[Question~1.1]{DESTV2024}, with a slope chosen for each
map, gives the prescribed slope $f(1)$ at twice the cost. Let $C$ be a real number and $r\in\N$
such that for every $n\in\N$ and every map $P\colon\Z\to\Mn n$ with
$\rk\bigl(P(a+b)-P(a)-P(b)\bigr)\le r$ for all $a,b\in\Z$ there is $A\in\Mn n$ with
$\rk(P(x)-xA)\le C$ for all $x\in\Z$. Let $k$ be a field of characteristic zero, $L$ and $M$ vector
spaces over $k$ and $f\colon\Z\to\Hom_k(L,M)$ a map with $\rank(\dfct f(a,b))\le r$ for all
$a,b\in\Z$. Then for every $j\in\Z$ the rank of $f(j)-jf(1)$ is a natural number $n$ with $n\le2C$.
For the Hamming weight, the passage from an approximation $xv$ to the slope $f(1)$ at twice the
cost is given in \cite[Remark~1.11]{DESTV2024}. For the proof, let $h(a)=f(a)-af(1)$; as in the first paragraph of the
proof of \cref{cor:reverse}, $\rank(h(j))$ is a natural number $n$, and \cref{lem:compression}
gives $u\colon\Z\to\Mn n$ with $u(1)=0$, $u(j)$ invertible and defects of rank at most $r$. The
hypothesis gives $A$ with $\rk(u(x)-xA)\le C$ for all $x$; then
$n=\rk(u(j))\le\rk(u(j)-jA)+\rk(jA)\le C+\rk(A)$ and $\rk(A)=\rk(u(1)-A)\le C$, so $n\le2C$.

In the forward direction, \cref{cor:coefficient} turns a bound $Kr$ on $\Z$ into the coefficient
$6K+3$ on finite groups.

\subsection{Normalisation and compression}

\begin{lemma}[Normalisation]\label{lem:odd-index}
Let $k$ be a field and $L,M$ vector spaces over $k$.
\begin{enumerate}[label=(\alph*)]
\item For every map $f\colon\Z\to\Hom_k(L,M)$ and all $a,b\in\Z$,
\[
\bigl(f(a+b)-(a+b)f(1)\bigr)-\bigl(f(a)-af(1)\bigr)-\bigl(f(b)-bf(1)\bigr)=f(a+b)-f(a)-f(b).
\]
\end{enumerate}
Let moreover $r\in\N$ and let $h\colon\Z\to\Hom_k(L,M)$ be a map with
$\rank(\dfct h(a,b))\le r$ for all $a,b\in\Z$.
\begin{enumerate}[label=(\alph*),resume]
\item $\rank(h(0))\le r$, and $\rank(h(j))\le\rank(h(-j))+2r$ for every $j\in\Z$.
\item If $h(1)=0$, then for every $j\in\Z$
\[
\rank(h(j))\le\rank(h(j+1))+r\qquad\text{and}\qquad\rank(h(j+1))\le\rank(h(j))+r,
\]
and $\rank(h(N))\le(N+1)r$ for every $N\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use $\rank(-g)=\rank(g)$ and $\rank(g\pm g')\le\rank(g)+\rank(g')$, inequalities of cardinals in
which nothing is subtracted. (a) follows from $(a+b)f(1)=af(1)+bf(1)$, and (b) from
$\dfct h(0,0)=-h(0)$ and $h(j)=h(0)-h(-j)-\dfct h(j,-j)$. (c) Since $h(1)=0$,
$\dfct h(j,1)=h(j+1)-h(j)$, which gives both inequalities, and the bound at $N$ follows by
induction on $N$ from $\rank(h(0))\le r$.
\end{proof}

By (a), $h(j)=f(j)-jf(1)$ has the defects of $f$ and $h(1)=0$, and by (b) and (c) its values have
finite rank. The next lemma turns such a value into an invertible complex matrix.

\begin{lemma}[Compression]\label{lem:compression}
Let $k$ be a field, $L,M$ vector spaces over $k$, $r\in\N$, $j\in\Z$ and $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $h\colon\Z\to\Hom_k(L,M)$ be a map with $h(1)=0$, $\rank(\dfct h(a,b))\le r$ for all
$a,b\in\Z$ and $\rank(h(j))=n$. Then there is a map $u\colon\Z\to\Mat_{\nset n\times\nset n}(k)$ with
$u(1)=0$, $u(j)$ invertible and $\rk(\dfct u(a,b))\le r$ for all $a,b\in\Z$.
\item Let $k$ have characteristic zero and let $u\colon\Z\to\Mat_{\nset n\times\nset n}(k)$ be a map
with these three properties. Then there is a map $u'\colon\Z\to\Mn n$ with $u'(1)=0$, $u'(j)$
invertible and $\rk(\dfct u'(a,b))\le r$ for all $a,b\in\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $R\subseteq M$ be the range of $h(j)$, of dimension $n$. Choose a complement $L'$ of the
kernel of $h(j)$ in $L$, a complement $M'$ of $R$ in $M$ and the projection $\pi\colon M\to R$
along $M'$. For $a\in\Z$ let $\varphi(a)\colon L'\to R$ be $x\mapsto\pi(h(a)x)$. The map
$\varphi(j)$ is an isomorphism, since $\pi$ is the identity on $R$. Choose a basis $(b_i)$ of $R$,
let $b'_i=\varphi(j)^{-1}b_i$, and let $u(a)$ be the matrix of $\varphi(a)$ in these bases. Then
$u(1)=0$, $u(j)=I_n$, and $\dfct u(a,b)$ is the matrix of $x\mapsto\pi(\dfct h(a,b)x)$, whose rank is
at most $\rank(\dfct h(a,b))\le r$.

(b) Write every defect as $\dfct u(a,b)=U_{a,b}V_{a,b}$ with $\rk(\dfct u(a,b))$ columns of
$U_{a,b}$. The subfield $K$ of $k$ generated by the entries of all $u(a)$, $U_{a,b}$ and $V_{a,b}$
is countable and has characteristic zero, so it has an injective ring homomorphism
$\sigma\colon K\to\C$. Let $u'(a)$ be $u(a)$ with $\sigma$ applied to its entries. Ring
homomorphisms commute with sums, products and determinants, so $u'(1)=0$,
$\det u'(j)=\sigma(\det u(j))\ne0$, and $\dfct u'(a,b)=U_{a,b}^\sigma V_{a,b}^\sigma$ has rank at
most the number of columns of $U_{a,b}$, which is at most $r$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the least real number $C$ such that
$\card G\sum_x\rk(F(x))\le C\sum_x\sum_y\rk(\dfct F(x,y))$ for every finite group $G$, every field
$k$ in which $\card G\ne0$, all finite-dimensional $k$-vector spaces $V,W$ and every map
$F\colon G\to\Hom_k(V,W)$? What are the least real numbers that can replace $24$ and $25$ in
\cref{thm:groups}(c) and $152$ in \cref{thm:groups}(b)? What is the infimum of the positive real
numbers $c$ for which the inequality of \cref{thm:integral}(a) holds for every finite group $G$,
all finite sets $I,J$, every map $F\colon G\to\MatZ IJ$, every prime $p$ and every $e\in\N$, without a hypothesis on the
rational ranks, and what is the least coefficient that can replace $9$ in \cref{thm:integral}(c)?
\item For a finite group $G$ and a finite commutative ring $S$ in which $\card{\ab G}$ is a unit,
let $C(G,S)\in[0,\infty]$ be the infimum of the real numbers $C$ such that
\[
\card G\sum_x\lS S{F(x)}\le C\sum_x\sum_y\lS S{\dfct F(x,y)}
\]
for all finite sets $I,J$ and every map $F\colon G\to\Mat_{I\times J}(S)$; by
\cref{lem:unit-abelianization}, $C(G,S)\le\card G^2$. How does $C(G,S)$ depend on the structure of
$G$?
\item Is there a real number $C$ such that for every $d\ge1$, every field $k$ of characteristic
zero, all $k$-vector spaces $L,M$, every $r\in\N$ and every map $f\colon\Z^d\to\Hom_k(L,M)$ with
$\rank(\dfct f(a,b))\le r$ for all $a,b\in\Z^d$ there is an additive map
$A\colon\Z^d\to\Hom_k(L,M)$ with $\rank(f(a)-A(a))\le Cr$ for every $a\in\Z^d$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a numbered statement, including auxiliary
declarations where the printed statement combines several facts, and the files that contain them.
For \cref{thm:groups,thm:obstruction} and the numbered statements of
\cref{sec:images,sec:prism,sec:selection} they are, unless a row names other files, declarations of
batch \texttt{B0160} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revC}{8}} and of the Lake
project \texttt{papers/P0030/lean-images} of \cite{li2026math}; for \cref{thm:integral,thm:cyclic} and
the numbered statements of \cref{sec:arithmetic} declarations of batch \texttt{B0091} at commit
\texttt{\StrLeft{\revB}{8}} and of the Lake project \texttt{papers/P0030/lean-integral}; for
\cref{cor:lower-four} and the numbered statements of \cref{sec:reduction} declarations of batch
\texttt{B0033} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project \texttt{papers/P0030/lean}.

A path such as \texttt{B0033/Statements/Main.lean} denotes the file
\path{batches/B0033/B0033/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0033}, and the names in it are relative to the namespace \texttt{B0033}, with the further
prefix \texttt{Statements} for the names in \texttt{B0033/Statements/Main.lean}. A path such as
\texttt{B0091/Integral/Main.lean} denotes the file \path{batches/B0091/B0091/Integral/Main.lean} of
\cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0091}, and the names in it are relative to the namespace \texttt{B0091}, with the
further prefix \texttt{Statements} for the names in \texttt{B0091/Statements/Main.lean}. The
names in \texttt{B0033/Statements/Main.lean} and \texttt{B0033/Verify.lean} refer to commit
\texttt{\StrLeft{\rev}{8}}; the names in every other file of batch \texttt{B0033} named in the table
refer to the directory \path{batches/B0033/B0033} at commit \texttt{\StrLeft{\revB}{8}}, where some
auxiliary declarations carry later names than at \texttt{\StrLeft{\rev}{8}}. Batch \texttt{B0091}
contains, in its directory \path{batches/B0091/B0033}, the same files at that commit except
\path{Verify.lean}, and the copies are not listed separately. A path such as
\texttt{B0160/Prism/Orientation.lean} denotes the file
\path{batches/B0160/B0160/Prism/Orientation.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}, the commit of the
tag \texttt{B0160}, and the names in it are relative to the namespace \texttt{B0160}, with the
further prefix \texttt{Statements} for the names in \texttt{B0160/Statements/Main.lean}. Batch
\texttt{B0160} contains, in its directory \path{batches/B0160/B0074}, unchanged copies of the files
of batch \texttt{B0074} on which its proofs depend; a path such as \texttt{B0074/Shift.lean} denotes
the file of batch \texttt{B0074} of \cite{clarelab2026B0074}, identical to its copy, and the copies
are not listed separately. A path such as \texttt{P0030/Theorems.lean} denotes the file
\path{papers/P0030/lean/P0030/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0030}. A path such as \texttt{P0030Integral/Theorems.lean} denotes the
file \path{papers/P0030/lean-integral/P0030Integral/Theorems.lean} of \cite{li2026math}, and the
names in it are relative to the namespace \texttt{P0030Integral}. A path such as
\texttt{P0030Images/Theorems.lean} denotes the file
\path{papers/P0030/lean-images/P0030Images/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0030Images}. The Lake project \texttt{papers/P0030/lean}
requires Mathlib, batch \texttt{B0033} and batch \texttt{B0074} of \cite{clarelab2026B0074}, the
Lake project \texttt{papers/P0030/lean-integral} requires Mathlib and batches \texttt{B0091} and
\texttt{B0160}, and the Lake project \texttt{papers/P0030/lean-images} requires Mathlib and batch
\texttt{B0160}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:groups}] \path{mean_rank_218}, \path{mean_image_152}, \path{exists_selection_of_zero}, \path{card_mul_sum_le_of_uniform_of_zero}, \path{R0392}, \path{AverageRankFiniteGroups}, \path{average_rank_finite_groups}, \path{finrank_range_eq_rank_toMatrix}, \path{rank_add_le}, \path{rank_neg}, \path{thm_groups}, \path{R0390}, \path{AverageImageFiniteGroups}, \path{average_image_bounds_finite_groups}, \path{average_image_finite_groups_finite_ring}, \path{average_image_finite_groups}, \path{thm_group_images}, \path{cor_group_mean}, \path{R0389}, \path{AverageImageFiniteAbelian}, \path{logImage}, \path{average_image_bounds_finite_abelian}, \path{sum_sum_sum_comm}, \path{isUnit_natCast_ringEquiv_pi}, \path{mul_sum_le_of_forall}, \path{mul_sum_le_of_forall_add}, \path{pointwise_image_finite_abelian_finite_ring}, \path{average_image_finite_abelian_finite_ring}, \path{thm_abelian_images}, \path{cor_abelian_pointwise}, \path{cor_abelian_mean}, \path{pointwise_of_period_local}, \path{cor_unit_period}, \path{card_sq_mul_logImage_le_of_prism}, \path{exists_prism_matrices}, \path{exists_ringEquiv_pi_isLocalRing}, \path{logImage_eq_sum_of_ringEquiv}, \path{logImage_sub_sub_eq_sum}, \path{R0391}, \path{UniformImageFiniteOrder}, \path{uniform_image_finite_order_finite_ring}, \path{prop_unit_exponent}, in \path{P0030Images/Selection.lean}, \path{B0160/Verify.lean}, \path{B0160/Statements/Main.lean}, \path{B0160/Field.lean}, \path{B0074/Rank/Basic.lean}, \path{P0030Images/Theorems.lean}, \path{B0160/FiniteRing.lean}, \path{B0160/Main.lean}, \path{P0030Images/Period.lean}, \path{B0160/Prism/Pointwise.lean}, \path{B0160/Prism/Solution.lean}, \path{B0160/Image/Product.lean}
\item[\cref{cor:lower-four}] \path{cor_coefficient_ge_four}, \path{cen}, \path{ind}, \path{dft}, \path{centeredMap}, \path{finrank_smul_id}, \path{centeredMap_defect}, \path{sum_ind_cen}, \path{dft_ne}, \path{dft_ne_zero_of}, \path{row_count}, \path{sum_row_count}, \path{sum_dft_eq}, \path{sum_mult_fin}, \path{finrank_centeredMap}, \path{finrank_centeredMap_defect}, \path{sum_centeredMap}, \path{sum_centeredMap_defect}, \path{sum_centeredMap_defect_eq}, \path{card_centeredMap_defect}, \path{ring_mean_coefficient_ge_four}, \path{pointwise_coefficient_ge}, \path{column_coefficient_necessary}, \path{cenMap}, \path{cenMap_defect}, \path{wrap}, \path{sum_cenMap_defect_le}, \path{sum_cenMap_ge}, \path{sum_fin_sum_fin}, \path{cen_cast_ne_zero}, \path{logImage_le_log_of_fin_one}, \path{logImage_of_fin_one}, \path{logImage_one_fin_one}, \path{logImage_of_fin_one_le}, \path{logImage}, in \path{P0030/Lower.lean}, \path{P0030Images/Sharpness.lean}, \path{B0160/Statements/Main.lean}
\item[\cref{thm:obstruction}] \path{R0390}, \path{R0389}, \path{AverageImageFiniteGroups}, \path{AverageImageFiniteAbelian}, \path{no_average_image_bound}, \path{no_average_image_bound_abelian}, \path{cor_group_failure}, \path{cor_abelian_failure}, in \path{B0160/Verify.lean}, \path{B0160/Statements/Main.lean}, \path{B0160/FiniteRing.lean}, \path{P0030Images/Theorems.lean}
\item[\cref{thm:integral}] \path{rank_mean_153}, \path{rank_abelian_25}, \path{rank_mean_25}, \path{cor_local_coefficient}, \path{cor_sum_coefficient}, \path{R0210}, \path{IntegralNearAdditiveFiniteGroups}, \path{integral_near_additive_finite_groups}, \path{sum_le_log_determinantalDivisor}, \path{log_determinantalDivisor_le_height}, \path{thm_integral_finite_groups}, \path{thm_sum_le_log_divisor}, \path{cor_transfer_153}, \path{cor_transfer_25}, \path{cor_good_prime_zero}, \path{cor_good_prime_zero_abelian}, \path{rank_mean_219}, \path{exists_large_prime}, \path{log_imageCard_prime_eq}, \path{log_imageCard_prime_le}, \path{coprime_mean_153}, \path{coprime_abelian_25}, \path{cor_transfer_219}, \path{le_factorization_mul_log}, \path{log_imageCard_le}, \path{sub_log_imageCard_le}, in \path{P0030Integral/Images.lean}, \path{P0030Integral/Coefficient.lean}, \path{B0091/Verify.lean}, \path{B0091/Statements/Main.lean}, \path{B0091/Integral/Main.lean}, \path{P0030Integral/Theorems.lean}
\item[\cref{thm:cyclic}] \path{R0211}, \path{IntegralNearAdditiveCyclic}, \path{integral_near_additive_cyclic}, \path{integral_near_additive_no_rank_bound}, \path{val_add_sub_val_sub_val}, \path{card_carry}, \path{sum_carry}, \path{rationalRank_smul_one}, \path{determinantalDivisor_smul_one}, \path{determinantalDivisor_zero_eq_one}, \path{cyclic_rank}, \path{cyclic_determinantalDivisor}, \path{cyclic_height}, \path{imageCard_eq_one_of_dvd}, \path{imageCard_unit_smul_one}, \path{two_mul_card_not_dvd}, \path{cyclic_sum_lower}, \path{thm_integral_cyclic}, \path{thm_no_rank_bound}, in \path{B0091/Verify.lean}, \path{B0091/Statements/Main.lean}, \path{B0091/Integral/Cyclic.lean}, \path{P0030Integral/Theorems.lean}
\item[\cref{lem:product}] \path{exists_ringEquiv_pi_isLocalRing}, \path{logImage_eq_sum_of_ringEquiv}, \path{logImage_sub_sub_eq_sum}, \path{natCard_range_comp}, \path{natCard_range_mulVecLin}, \path{logImage_eq}, \path{logImage_nonneg}, \path{logImage_zero}, \path{logImage_neg}, \path{natCard_range_pos}, \path{natCard_range_add_le}, \path{logImage_add_le}, \path{logImage_sub_le}, \path{logImage_sum_le}, \path{logImage}, in \path{B0160/Image/Product.lean}, \path{B0160/Image/Basic.lean}, \path{B0160/Statements/Main.lean}
\item[\cref{lem:kronecker}] \path{imageFinrank}, \path{natCard_range_piMap}, \path{kronecker_map_mulVec_apply}, \path{free_range_of_idempotent}, \path{natCard_range_of_idempotent}, \path{natCard_range_kronecker}, \path{logImage_kronecker}, \path{natCard_eq_pow_imageFinrank_one}, \path{imageFinrank_one_pos}, \path{sum_imageFinrank_le}, \path{natCard_range_comp}, in \path{B0160/Image/Kronecker.lean}, \path{B0160/Image/Basic.lean}
\item[\cref{lem:cyclotomic}] \path{cyclotomic_dvd_geom_sum_rat}, \path{cyclotomic_dvd_geom_sum_int}, \path{isPrincipalRootOfUnity_root}, \path{free_adjoinRoot_cyclotomic}, \path{finite_adjoinRoot_cyclotomic}, \path{finite_type_adjoinRoot_cyclotomic}, \path{nontrivial_adjoinRoot_cyclotomic}, \path{isUnit_natCast_adjoinRoot}, \path{IsPrincipalRootOfUnity}, \path{IsPrincipalRootOfUnity.sum_pow_val_mul}, \path{pow_val_add}, \path{pow_val_mul}, \path{sum_zmod_val}, in \path{B0160/Spectral/Cyclotomic.lean}, \path{B0160/Spectral/Projection.lean}, \path{B0074/Shift.lean}, \path{B0074/Rank/Projection.lean}
\item[\cref{lem:spectral}] \path{eigenprojection}, \path{pow_mul_eigenprojection}, \path{sum_eigenprojection}, \path{eigenprojection_mul}, \path{pow_eq_sum_eigenprojection}, \path{commute_eigenprojection}, \path{eigenprojection_mul_eq}, \path{eigenprojection_smul_one}, \path{IsPrincipalRootOfUnity.sum_pow_val_mul}, \path{sum_kronecker}, \path{kronecker_sub}, \path{eigenKroneckerSum}, \path{pairSum}, \path{pairSum_add}, \path{pairSum_sub}, \path{pairSum_congr}, \path{eigenKroneckerSum_eq_pairSum_left}, \path{eigenKroneckerSum_eq_pairSum_right}, \path{pairSum_const}, \path{pairSum_add_eq}, \path{smul_one_pow}, \path{eigenKroneckerSum_smul_one_mul}, \path{eigenprojection_pair_mul}, \path{pairWeight}, \path{sum_pairWeight_le}, \path{logImage_pairSum_le}, \path{pow_val_add}, \path{pow_val_mul}, \path{sum_pairWeight_eq}, \path{sum_imageFinrank_eq}, in \path{B0160/Spectral/Projection.lean}, \path{B0160/Spectral/PairSum.lean}, \path{B0160/Prism/Vertex.lean}, \path{B0074/Shift.lean}, \path{P0030Images/Spectral.lean}
\item[\cref{lem:orientation}] \path{orientation}, \path{prismMatrix}, \path{inEdge}, \path{outEdge}, \path{edgesAt}, \path{cycleEdges}, \path{prismMatrix_inEdge}, \path{prismMatrix_outEdge}, \path{all_edgesAt_or_prismMatrix_eq_zero}, \path{prismMatrix_eq_zero}, \path{perm_edgesAt}, \path{inEdge_bijective}, \path{outEdge_bijective}, \path{count_cycleEdges_balanced}, \path{inEdge_separated}, \path{outEdge_separated}, \path{sum_inEdge}, \path{sum_outEdge}, \path{circulation}, \path{circulation_balanced}, \path{k33Tail}, \path{k33Head}, \path{incidence}, \path{prismTail}, \path{prismHead}, \path{prismIncidence}, in \path{B0160/Prism/Orientation.lean}, \path{B0074/NearAdditive/Main.lean}, \path{B0074/Statements/Main.lean}
\item[\cref{prop:prism-matrices}] \path{indicatorZero}, \path{commute_inEdge_of_isGroupSolution}, \path{commute_outEdge_of_isGroupSolution}, \path{vertex_relation_of_isGroupSolution}, \path{exists_prism_matrices}, \path{exists_prism_permutation_solution}, \path{IsGroupSolution.centralizer_shift}, \path{IsGroupSolution}, \path{IsGroupSolution.map}, \path{monomialMatrix_shiftHom}, \path{monomialHom}, \path{monomialHom_apply}, \path{shift_zpow}, \path{k33_isSimple}, \path{k33_triangleFree}, \path{k33_three_le_degree}, in \path{B0160/Prism/Solution.lean}, \path{B0074/Solutions.lean}, \path{B0074/GroupSolution.lean}, \path{B0074/MonomialRepresentation.lean}, \path{B0074/Shift.lean}, \path{B0074/NearAdditive/Main.lean}
\item[\cref{prop:cancellation}] \path{vertex_identity}, \path{pairSum_shift_eq}, \path{defect}, \path{defect_map}, \path{logImage_le_of_vertex_sums}, \path{logImage_le_of_circulation}, in \path{B0160/Prism/Vertex.lean}
\item[\cref{prop:local-abelian}] \path{card_sq_mul_logImage_le_of_prism}, \path{card_sq_mul_logImage_le}, \path{pointwise_image_finite_abelian}, \path{average_image_finite_abelian}, \path{card_mul_sum_comp_eq}, \path{sum_sum_add_eq}, \path{circulationPair}, \path{circulationPair_apply}, \path{circulation_single}, \path{circulationPair_surjective}, \path{sum_circulation_pair}, \path{sum_weighted_circulation}, in \path{B0160/Prism/Pointwise.lean}, \path{B0160/Main.lean}, \path{B0160/Prism/Average.lean}
\item[\cref{lem:transfer}] \path{exists_selection}, \path{exists_selection_of_zero}, \path{card_mul_sum_le_of_uniform_of_zero}, \path{card_mul_sum_le_of_uniform}, in \path{P0030Images/Selection.lean}, \path{B0160/GroupAverage.lean}
\item[\cref{lem:normalized-field}] \path{rank_le_of_defect_le}, \path{rank_le_rank_map}, \path{pow_val_one}, \path{exists_mul_mul_eq_one}, \path{rank_map_le}, \path{rank_sum_le_of_solution}, \path{prismIncidence_false}, \path{prism_loopless}, \path{incidence_ne_zero}, \path{k33Tail}, \path{k33Head}, \path{k33_isSimple}, \path{k33_triangleFree}, \path{k33_three_le_degree}, \path{k33_prism_head_surjective}, \path{k33_prism_sum_degree}, \path{exists_prism_permutation_solution}, \path{IsGroupSolution.centralizer_shift}, \path{IsGroupSolution}, \path{IsGroupSolution.map}, \path{monomialMatrix}, \path{monomialHom}, \path{monomialHom_apply}, \path{monomialMatrix_shiftHom}, \path{pow_val_add}, \path{shift}, \path{shift_zpow}, \path{incidence}, \path{degree}, \path{prismTail}, \path{prismHead}, \path{prismIncidence}, in \path{B0160/Field.lean}, \path{B0160/Main.lean}, \path{B0074/Rank/Basic.lean}, \path{B0074/Rank/SolutionBound.lean}, \path{B0074/Graph/Incidence.lean}, \path{B0074/NearAdditive/Main.lean}, \path{B0074/Solutions.lean}, \path{B0074/GroupSolution.lean}, \path{B0074/MonomialRepresentation.lean}, \path{B0074/Shift.lean}, \path{B0074/Statements/Main.lean}
\item[\cref{cor:coefficient}] \path{cor_mean_rank_of_integer}, \path{mean_rank_le_of_uniform}, \path{uniform_of_integer}, in \path{P0030/Coefficient.lean}
\item[\cref{lem:scalar-failure}] \path{exists_prime_dvd_not_isUnit}, \path{exists_ne_zero_nsmul_eq_zero}, \path{exists_linearMap_eq_one}, \path{exists_addMonoidHom_zmod_eq_one}, \path{nonzero_additive_of_nonunit_order}, in \path{B0160/Sharpness.lean}
\item[\cref{lem:unit-abelianization}] \path{logImage_le_sum_of_unit_abelianization}, \path{mean_le_sq_of_unit_abelianization}, \path{mulVec_blocks}, \path{logImage_blocks_le}, \path{mulVec_mem_range_blocks}, in \path{P0030Images/Converse.lean}
\item[\cref{prop:smith}] \path{smith_form_identities}, \path{smith_rank}, \path{smith_determinantalDivisor}, \path{smith_log_imageCard}, \path{smith_a_ne_zero}, \path{smith_minor}, \path{imageCard_smith}, \path{card_range_intCast_mul}, \path{log_imageCard_le}, \path{sub_log_imageCard_le}, \path{exists_linearIndependent_col}, \path{exists_submatrix_det_ne_zero}, \path{exists_embedding_det_ne_zero}, \path{determinantalDivisor_nonneg}, \path{determinantalDivisor_dvd}, \path{determinantalDivisor_ne_zero}, \path{one_le_determinantalDivisor}, \path{exists_minor_not_dvd}, \path{exists_intCast_eq}, \path{map_mulVec_intCast}, \path{imageCard_le}, \path{imageCard_submatrix_le}, \path{index_dvd_natAbs_det}, \path{pow_le_imageCard_mul}, in \path{P0030Integral/Corollaries.lean}, \path{B0091/Integral/Main.lean}, \path{B0091/Integral/Minor.lean}, \path{B0091/Integral/Image.lean}
\item[\cref{lem:minor-height}] \path{log_determinantalDivisor_le}, \path{sq_det_submatrix_le}, \path{conjTranspose_mul_self_eq_add}, \path{mul_conjTranspose_self_eq_add}, \path{det_one_add_eq_prod}, \path{one_le_det_one_add}, \path{det_le_det_one_add}, \path{exists_eq_mul_conjTranspose}, \path{det_le_det_add}, \path{det_one_add_le}, in \path{B0091/Integral/Height.lean}, \path{B0091/Integral/Determinant.lean}
\item[\cref{lem:three-terms}] \path{height_sub_sub_le}, \path{log_det_one_add_sub_sub_le}, \path{one_le_det_one_add_transpose_mul_self}, \path{det_one_add_sub_sub_le}, \path{det_one_add_add_le}, \path{posSemidef_one_sub_inv}, \path{det_one_add_three_le}, in \path{B0091/Integral/Height.lean}, \path{B0091/Integral/Determinant.lean}
\item[\cref{cor:residues}] \path{coprime_mean_153}, \path{coprime_abelian_25}, \path{log_imageCard_eq_logImage}, \path{map_cast_sub_sub}, \path{cor_coprime_groups}, \path{cor_residue_failure_groups}, \path{map_intCast_sub_sub}, \path{nonzero_additive_of_nonunit_order}, in \path{P0030Integral/Images.lean}, \path{P0030Images/Coprime.lean}, \path{B0160/Sharpness.lean}
\item[\cref{prop:all-moduli}] \path{modLoss_sup}, \path{modLoss}, \path{card_range_intCast_mul_eq}, \path{exists_smith}, \path{imageCard_eq_prod_div}, \path{imageCard_mul}, \path{imageCard_pos}, \path{imageCard_mod_one}, \path{log_imageCard_of_le}, \path{modLoss_mul}, \path{modLoss_one}, \path{modLoss_prod}, \path{modLoss_factorization}, \path{sum_affine}, \path{sum_affine_two}, \path{modLoss_le}, in \path{P0030Integral/AllModuli.lean}
\item[\cref{cor:free-slope}] \path{cor_free_slope_two}, \path{lowerSlope}, \path{lowerMap}, \path{lowerSlope_defect}, \path{lowerMap_defect}, \path{lowerMap_two_le}, \path{lowerMap_sub_limit}, \path{lowerSlopeLimit}, \path{rank_diagonal_le_two}, \path{lowerEmb}, \path{lowerPoly}, \path{lowerEval}, \path{lowerPoly_eval}, \path{det_lowerPoly_ne_zero}, in \path{P0030/Lower.lean}
\item[\cref{cor:reverse}] \path{cor_reverse_centred}, \path{exists_int_matrix_model}, \path{exists_int_complex_model}, \path{crep}, \path{cperiod}, \path{val_add_cases}, \path{crep_add}, \path{crep_wrap}, \path{rank_bracket_le}, \path{cperiod_defect}, \path{rank_cperiod_defect}, \path{rank_cperiod_defect_of}, \path{rank_cperiod_one}, \path{rank_cperiod_succ}, \path{wrapCount}, \path{wrap_row_count}, \path{four_mul_sum_min}, \path{sum_val_zmod}, \path{sum_wrapCount}, \path{sum_rank_cperiod_defect}, in \path{P0030/Reverse.lean}
\item[\cref{lem:odd-index}] \path{defect_sub_smul_eq}, \path{lin_rank_neg}, \path{lin_rank_sub_le}, \path{rank_at_zero_le}, \path{rank_le_rank_neg_add}, \path{rank_le_rank_succ_add}, \path{rank_succ_le_rank_add}, \path{rank_natCast_le}, in \path{B0033/Reduction/Normalize.lean}
\item[\cref{lem:compression}] \path{exists_int_matrix_model}, \path{exists_int_complex_model}, \path{exists_rank_factor}, \path{exists_injective_ringHom_complex}, in \path{P0030/Reverse.lean}, \path{B0033/Reduction/Complex.lean}
\end{itemize}
\end{small}

\end{document}